\documentclass[11pt]{article}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={A Density Characterization of Bounded Merge-Width and a Cubic-Time Construction},
  pdfauthor={Qian Peng and Peiwei Wu}
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cF}{\mathcal{F}}
\DeclareMathOperator{\mw}{mw}
\DeclareMathOperator{\Tr}{Tr}
\newcommand{\cB}{\mathcal{B}}
\newtheorem{corollary}{Corollary}
\newcommand{\subd}{\operatorname{Sub}}
\title{A Density Characterization of Bounded\\
Merge-Width and a Cubic-Time Construction}
\author{Qian Peng\thanks{Corresponding author.
\href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}
\and Peiwei Wu}
\date{December 30, 2026}

\begin{document}
\maketitle

\begin{abstract}
A graph class $\cC$ has bounded merge-width if and only if, for
each fixed first-order transduction without copying, the graphs
whose once-subdivisions occur among its outputs on $\cC$ have
bounded average degree. For each fixed radius $r\ge1$, our
deterministic algorithm constructs a merge sequence of bounded
radius-$r$ width on $n$-vertex members of such a class in
$O_{\cC,r}(n^3)$ word operations, given only the adjacency matrix
and the radius. We give a self-contained proof of the equivalence of
bounded merge-width, bounded flip-width and dense bounded expansion
(Conjecture~1.17 of Dreier and Toru\'nczyk).

The density bound controls the joint range of two definable
maps. Counting traces within groups of rows then gives a linear
bound on the number of parts determined by a set of landmarks.
Resolved pairs accumulate as the parts merge. We choose nested
landmark sets and defaults so that at most three current
disagreements can replace any earlier resolution. On the last
edge of a walk, one disagreement at the current or preceding
level suffices to reach the destination part.

At sufficiently large fixed width, logarithmically many
simultaneous transitions suffice. The same holds for flip-game
rounds with a sufficiently large fixed palette. Half-graphs
show that both bounds have the right order.
\end{abstract}

\section{Introduction}\label{sec:intro}

The two ends of the path $2,1,3,4$ illustrate a difficulty in
measuring the width of a merge sequence. Suppose we merge $1$
and $4$. The new part contains both a neighbor and a nonneighbor
of $2$, so we have to record an exception. If we take adjacency
as the default between this part and $\{2\}$, the exception is
the nonedge $\{2,4\}$. Now merge all four vertices, taking
nonadjacency as the default. The exceptions to this new default
are just the edges of the path, which put $4$ at distance three
from $2$. The pair we recorded at the first merge still joins
them in one step.

This distinction matters because width counts the old parts
reachable by short walks along \emph{all} pairs resolved so far.
How far apart can the ends of an earlier resolution be in the
graph of current disagreements? With the defaults we shall choose,
three steps always suffice, however often the default has changed.
For the last edge of a walk we need only reach the right part,
possibly at a different vertex.

We seek to characterize the classes admitting merge sequences
of bounded width at each fixed radius.
Dreier and Toru\'nczyk~\cite[Conjecture~1.17]{DT} ask whether
the following properties of a graph class are equivalent.
\begin{enumerate}
\item\label{it:merge} It has bounded merge-width.
\item\label{it:flip} It has bounded flip-width.
\item\label{it:dense} Every weakly sparse class it transduces
      has bounded expansion.
\end{enumerate}
Dreier and Toru\'nczyk~\cite[Theorem~1.7]{DT} prove
$(\ref{it:merge})\Rightarrow(\ref{it:flip})$.
The implication $(\ref{it:flip})\Rightarrow(\ref{it:dense})$
follows from Toru\'nczyk~\cite[Theorem~6.3 and Corollary~8.3]{T},
who conjectured its converse~\cite[Conjecture~11.4]{T}. We prove
$(\ref{it:dense})\Rightarrow(\ref{it:merge})$. In fact, we need
only test outputs obtained by subdividing every edge of a graph
once. Every nonempty output of this form has average degree less
than four, even when we start with a clique. The density we need
to bound is that of the graph \emph{before} subdivision, which
we can recover as a depth-one minor of the output.

Theorem~\ref{thm:main} gives a deterministic cubic-time construction
of bounded-width merge sequences for each fixed radius on every
class of bounded merge-width.
This answers the question of Dreier and Toru\'nczyk
\cite[Discussion, pp.~11--12]{DT} about an absolute polynomial
exponent. The algorithm receives no description of the class,
although the bounds on width and running time are uniform over
the class for each fixed radius. For a single input graph, the
comparison with the optimum in Corollary~\ref{cor:radius} uses
a larger radius.

Call a class \emph{translinear} if each of its transduction images has
linear neighborhood complexity. Thus, in each image, the number
of distinct neighborhoods restricted to a nonempty set $A$ is
$O(|A|)$, with a constant depending on the transduction.
For such classes Dreier, M\"ahlmann, Pilipczuk and
Toru\'nczyk~\cite[Theorem~9.2]{DMPT} obtain width
$O_{\cC,r}(\log^{12r+4} n)$ in time $O_{\cC,r}(n^3\log^2 n)$.
Two sources of logarithmic loss are already visible in their
construction. Their ordering can require logarithmic alternation
even on cographs, and combining the levels costs another
logarithmic factor. We choose landmarks at all levels together
and compare each earlier resolution directly with the current
partition. The resulting bound is independent of the number of
levels. Corollary~\ref{cor:tests} identifies translinearity with
bounded merge-width, as proposed by Bonamy and Geniet
\cite[Conjecture~1.7]{BG}.

Two recent arguments are particularly close to ours. The
notes~\cite{SB} relate linear traces to the density of graphs
of two-element traces, with finitely many tagged copies allowed.
Aryan Poonacha's public proof~\cite{AP} of
$(\ref{it:flip})\Rightarrow(\ref{it:merge})$ uses simultaneous
choices of landmark sets, sampling inside a coarse part and a
three-step argument after refinement. The density hypothesis gives us
no game strategy to guide the choice of landmarks. We derive a
linear bound on the number of parts from subdivision witnesses
and sample inside a part only when two rows require conflicting
defaults. We also prove both forward
implications in Section~\ref{sec:forward}, so the proof of the
equivalence is self-contained.

\subsection{Transductions and density}

All graphs are finite, simple and undirected. We write $V=V(G)$ and
use $E(x,y)\in\{0,1\}$ for the adjacency bit, with $E(x,x)=0$.
A \emph{test} consists of a fixed finite list of unary predicates and
a fixed first-order formula $\varphi(x,y)$ in the resulting graph
language. We call a unary predicate a \emph{mark}. Interpret the
marks arbitrarily and choose any subset of the original vertices
as the output domain. Quantifiers range over the entire marked
input. The output adjacency predicate is
\[
 x\ne y\ \land\ \bigl(\varphi(x,y)\lor\varphi(y,x)\bigr).
\]
We include all role restrictions in $\varphi$ before symmetrizing.
This is a first-order transduction without copying. Write
$\tau(\cC)$ for the set of possible outputs of the test $\tau$
on $\cC$, compared up to graph isomorphism. As in~\cite{DT},
$\cC$ \emph{transduces} $\mathcal D$ if
$\mathcal D\subseteq\tau(\cC)$ for a single test $\tau$.

A class is \emph{weakly sparse} if it excludes some $K_{t,t}$ as a
subgraph. A \emph{depth-$h$ minor} is given by pairwise disjoint
connected branch sets of internal radius at most $h$, with an edge
between the corresponding sets for every required adjacency. Unused
edges and vertices may be deleted. A class has \emph{bounded expansion}
if for every fixed nonnegative integer $h$ the average degrees of all
its depth-$h$ minors are bounded. The \emph{dense analogue of bounded
expansion} requires bounded expansion of every weakly sparse class
transduced by $\cC$~\cite[paragraph immediately preceding
Conjecture~1.17]{DT}.

Write $\subd(F)$ for the graph obtained by replacing each edge of
$F$ by a path of length two with its own new internal vertex. The
density of a nonempty graph $F$ is $|E(F)|/|V(F)|$.
In particular $\subd(F)\in\tau(\cC)$ requires an output isomorphic
to the entire subdivision, including isolated vertices. We take
average-degree ratios only for nonempty graphs. Equivalently, the
dense condition asks, for every test $\tau$, integer $t\ge1$ and
depth $h\ge0$, for one bound on the average degrees of depth-$h$
minors of all $K_{t,t}$-free outputs of $\tau$. Indeed, those
outputs form a weakly sparse subclass, and every weakly sparse
subclass lies in one such family.

\subsection{The cost of a merge}

A state of a \emph{merge sequence} on $G$ consists of a partition $P$
of $V$ and a set $J\subseteq\binom{V}{2}$ of resolved pairs.
In each unordered cell of $P$, including a cell inside one part,
all pairs outside $J$ must have the same adjacency bit. We may choose
either bit in an exhausted cell. The sequence starts with the discrete
partition and no resolved pairs and ends with one part. Partitions
coarsen and the sets of resolved pairs increase, with equality allowed.
Write $\cB_r(x;J)$ for the closed ball of radius $r$ in $(V,J)$.
The cost of a transition $(P,J)\longrightarrow(P',J')$ is
\begin{equation}\label{eq:price}
 \max_{x\in V}\bigl|\{D\in P:D\cap\cB_r(x;J')\ne\varnothing\}\bigr|.
\end{equation}
Thus we count \emph{old} parts using the \emph{new} resolved set.
The radius-$r$ width is the maximum transition cost, and $\mw_r(G)$
is its minimum over merge sequences. A class has \emph{bounded
merge-width} if $\mw_r$ is bounded on it for each fixed $r\ge 1$.

We allow simultaneous mergers of arbitrary arity, counting the
starting part in~\eqref{eq:price}. Interpolating with binary merges
preserves the minimum width, as does allowing merges of at most
three parts including binary merges (Section~\ref{sec:examples}).
The number of transitions may change. Initial resolutions allowed
in~\cite[Definition~3.1]{DT} can be deferred to the first transition,
since only its new resolved set enters the cost. Resolving all
remaining pairs in the last part costs at most one extra transition
of width one. At orders zero and one the trivial sequence has no
transitions and width one, with the empty partition terminal at
order zero. Width and game radii here are positive integers.
Radius zero would give width one for every graph.

In the second transition on the path, the old parts are
$\{1,4\}$, $\{2\}$ and $\{3\}$. The ball $\cB_1(4;J')$ meets
all three, whereas the current exceptions alone reach only
$\{1,4\}$ and $\{3\}$. In Section~\ref{sec:examples} we return
to the path to see why the bound on~\eqref{eq:price} uses the
disagreement graphs of two successive transitions.

Our main theorem gives the constructive direction of the
characterization. Its only density hypothesis concerns graphs
whose entire once-subdivisions occur as outputs.

\begin{theorem}\label{thm:main}
Let $\cC$ be any class of finite simple graphs. Suppose that for each
fixed first-order transduction $\tau$ without copying there is a
constant $c_\tau$ such that, for every simple graph $F$,
\begin{equation}\label{eq:subdivision}
 \subd(F)\in\tau(\cC)\quad\Longrightarrow\quad
 |E(F)|\le c_\tau |V(F)|.
\end{equation}
Then $\cC$ has bounded merge-width. There is a deterministic algorithm
taking just an adjacency matrix and an integer $r\ge1$ that constructs
a merge sequence. For each fixed $r$, on $n$-vertex graphs in $\cC$
it takes $O_{\cC,r}(n^3)$ word operations and gives radius-$r$ width
at most
\begin{equation}\label{eq:main}
 \max\left\{L(k-1),\ 1+2W\sum_{j=0}^{3r-3}W^j\right\},
 \qquad W=(k-1)(4k-1).
\end{equation}
Use $R=3r-3$ in~\eqref{eq:L} and take the first power of two $k$
satisfying~\eqref{eq:k}. Both $L$ and $k$ depend only on $\cC,r$.
Neither is supplied to the algorithm.
\end{theorem}

To see why condition~\ref{it:dense} implies~\eqref{eq:subdivision},
fix a test $\tau$. Its once-subdivided outputs exclude $K_{2,2}$,
since two distinct subdividing vertices cannot have the same two
ends. Assigning each subdividing vertex to either end gives a
depth-one model of $F$ by stars, including singleton stars for
isolated vertices. An average-degree bound $d$ on these minors
gives $c_\tau=d/2$, with the empty case immediate. Conversely,
Section~\ref{sec:forward} derives condition~\ref{it:dense} from
bounded merge-width by playing a merge sequence backwards and
applying Proposition~\ref{prop:dense}. No closure assumption on
$\cC$ is needed.

\subsection{Proof architecture}

We build a merge sequence by successively removing landmarks.
The estimate that makes this possible is~\eqref{eq:growth}.
A set $A$ of landmarks partitions the other vertices according
to their neighborhoods in $A$, with each landmark in a singleton
part. To follow a walk from a part we need to know which adjacency
bits occur on each of the other parts and on the part itself.
We therefore refine the partition $R=3r-3$ times, recording this
information for each vertex. Even after these refinements the
partition $T_R(A)$ has at most $L|A|$ parts for nonempty $A$.

Why should subdivision density bound the number of parts?
If a row specifies two distinct vertices, we can try to use
it as the subdividing vertex of the edge between them. After
discarding coincidences, this construction bounds the number
of joint values of two definable maps
(Lemma~\ref{lem:maps}). In Section~\ref{sec:count} we use it
twice when deleting columns from a matrix whose rows are grouped
by a definable map. We count traces separately in each group.
One application bounds the number of new groups formed when
we lower the dimension. The other bounds the number of groups
that still contribute to the loss on deletion. The estimate
allows a small multiple of the largest ratio of traces to
columns on the same graph. Applying it to a set of columns
attaining this ratio lets us absorb that term.
Section~\ref{sec:partitions} then gives the bound at each
refinement.

Even if we know how to thin a single set of landmarks, we
cannot make these choices independently. A landmark retained
at one level may have to be inserted two levels earlier.
In Section~\ref{sec:levels} we let all the sets grow together.
When two rows require opposite defaults on a large part, we
separate them by sampling inside that part. A capped sum bounds
the number of samples, and counting backwards from the last
level gives the shrinkage required in Lemma~\ref{lem:levels}
despite the extra insertions.

To see where nesting enters, consider the last level at which
an earlier resolution was a disagreement. Section~\ref{sec:walks}
gives a three-step walk between its ends, all of whose entries
have the default bit at that level. Nesting keeps the whole
coarse rectangle containing this walk in a single cell at every
later transition. Whenever the default reverses, each
step between distinct vertices becomes a disagreement. In
Section~\ref{sec:history} we make this replacement only for the
first $r-1$ edges of a walk, since on the last edge we need only
locate the destination part. This accounts for the depth $3(r-1)$.
Section~\ref{sec:algorithm} shows how to recognize successful
choices of landmarks without knowing $L$.

Corollary~\ref{cor:radius} bounds the width on one input in terms
of its flip-width at a larger radius. In Section~\ref{sec:rounds}
we allow a reduction factor $b\ge2$ at each active level.
This gives at most $1+\lceil\log_b n\rceil$ transitions or rounds
at width $O_{\cC,r}(b^{3r-2})$ or with $O_{\cC,r}(b^{2r-1})$
colors, respectively (Theorem~\ref{thm:rounds}).

\section{Counting traces by fixed transductions}\label{sec:count}

The density hypothesis bounds the number of edges in terms of
the number of branch vertices. To apply it to rows of
arbitrary length, we delete one column at a time. Two distinct
traces coalesce precisely when they differ only in that column.
We can then pair the column where they differ with a
representative of the group in which they occur.

\subsection{Two consequences of the density hypothesis}

Throughout this section and Section~\ref{sec:partitions} we
assume~\eqref{eq:subdivision}. The quantifier rank of a
formula is the maximum nesting depth of its quantifiers. For each
$b\ge2$, let $d_b$ be a nonnegative integer bounding the average
degree of every nonempty $F$ for which $\subd(F)$ is an output of
a test of rank at most $b$ with at most $b$ marks. We can choose
these bounds nondecreasingly. Indeed, over a fixed finite vocabulary
there are only finitely many formulas of bounded rank with given
free variables, up to equivalence. At rank zero the atomic diagram
suffices. At the next rank also record the set of lower-rank types
realized by extensions by one vertex. This information determines
all existential formulas of the new rank and their Boolean
combinations. Bound variables can be renamed by nesting depth.
Thus we may maximize over finitely many tests. All bounds are
uniform in the interpretations of the marks. We use fresh marks for
restrictions, keeping the previous ones unchanged.

\begin{lemma}[Two maps]\label{lem:maps}
Let $W$ be a marked set of vertices. Suppose that $f,g$ are maps
on $W$ to original vertices whose graphs are given by fixed
formulas on the marked input. Then
\[
 \bigl|\{(f(v),g(v)):v\in W\}\bigr|
 \le D\bigl(|f(W)|+|g(W)|\bigr)
\]
for a constant $D$ depending only on the formulas and $\cC$.
\end{lemma}

\begin{proof}
The path $f(v),v,g(v)$ suggests how to represent an ordered
value by a subdivision vertex. With $U=f(W)$ and $Z=g(W)$,
we choose one witness $v$ per value. By removing witnesses in
$U\cup Z$ and discarding diagonal values we lose at most
$|U\cup Z|+|U\cap Z|=|U|+|Z|$ values. Keeping one witness for
each remaining \emph{unordered} pair loses at most a factor of two.

Two fresh marks distinguish the retained witnesses from the
branch vertices $U\cup Z$. Joining each retained $v$ to the
branches $z$ with $f(v)=z$ or $g(v)=z$ gives a once-subdivision.
For a fixed budget $b$ covering this test there are at most
$d_b|U\cup Z|/2$ retained witnesses. Restoring the
factor of two and the discarded values gives $D=1+d_b$.
\end{proof}

The same construction bounds the dimension of a family of
traces. Here the two ends of an edge will be the only two
points of a trace on the branch vertices.

For a binary formula $F(v,z)$ write
$\Tr_A(v)=\{z\in A:F(v,z)\}$ for the \emph{trace} of $v$ on $A$.
A family of sets \emph{shatters} $B$ if its restrictions to $B$
include every subset of $B$. Its dimension is the largest size of
a shattered set, taken as zero for the empty family.

\begin{lemma}[Dimension]\label{lem:dim}
For every fixed $F$ the families of $F$-traces have uniformly
bounded dimension.
\end{lemma}

\begin{proof}
We use half of a shattered set for branches and the other half
to ensure that we can find witnesses outside the branches.
If $2s$ points are shattered with $s\ge2$, each pair among the
first $s$ occurs as a trace on those points for at least $2^s$
rows, since we may vary the other $s$ bits freely. As $2^s>s$,
we can choose a witness outside the branches for each pair,
and distinct pairs necessarily have distinct witnesses. Two
marks single out the witnesses and the branches, so the
$F$-incidences between them give $\subd(K_s)$. Hence $s-1\le d_b$ at a fixed test budget.
\end{proof}

\subsection{Projection with grouped rows}

We now use the dimension bound to prove a linear estimate for
the number of traces. We first allow the constant to depend on
the input and then bound it uniformly. For a fixed nonempty
marked input and binary test $F$, let $t_F(B)$ denote the
number of distinct $F$-traces of
\emph{all} vertices on $B$, and put
\[
 \rho=\max\left\{1,\ \max_{\varnothing\ne B\subseteq V}
                        \frac{t_F(B)}{|B|}\right\}.
\]
The same trace can occur in several groups of rows, and we
need to count it once in each. We group a marked set of rows
by a map $\kappa$ to original vertices given by a fixed formula
and call its values \emph{keys}. For each used key $\alpha$,
let $f_\alpha(B)$ count the distinct traces on $B$ in its group.

Dreier, M\"ahlmann, McCarty, Pilipczuk and Toru\'nczyk
\cite[\S~2 and Appendix~A, Lemmas~19 and~25]{DMMPT} already
count projected traces separately in each group and pass to
definable groups of smaller VC-dimension. Deleting a column
loses one trace for each Hamming edge in that direction. We
use the two-map bound to control how many groups contribute
to this loss at each deletion. We first recall the unit-distance
edge bound of Haussler, Littlestone and Warmuth~\cite{HLW}.
See also Haussler~\cite[Lemma~2]{Haussler}.

\begin{lemma}[Grouped projection]\label{lem:groups}
For fixed $F$, fixed key formula, integers $e\ge0$ and $t\ge1$,
there is a constant $C_e(t)$ uniform over inputs and markings
with the following property. If $|A|=m$, there are $n$ used keys,
and the family in each key on $A$ has dimension at most $e$, then
\begin{equation}\label{eq:projection}
 \sum_\alpha f_\alpha(A)\le C_e(t)(m+n)+\frac{\rho m}{t}.
\end{equation}
The same $F$ on all vertices defines $\rho$ throughout.
\end{lemma}

The point of the last term is that its coefficient can be made
arbitrarily small. We set aside the first $h$ traces per key
at a total cost of at most $hn$. The larger we choose $h$, the
smaller the number of keys still contributing to the loss,
relative to the global trace count. The same $\rho$ controls
that count throughout the deletions.

\begin{proof}
To express the loss as an edge count, we join two sets in a
family $\cF$ if they differ in exactly one coordinate. The edges
in any one direction form a matching, and deleting the
corresponding coordinate identifies the ends of each such edge.

If $\cF$ has dimension at most $e$, its graph has at most
$e|\cF|$ edges. The same estimate applies to every subfamily
since dimension cannot increase. We induct on the number of
coordinates, with the empty and zero-dimensional cases immediate.
Splitting at one coordinate and projecting it away gives
$L_0,L_1$. Each edge inside a half occurs in the
union, and each edge counted twice occurs in the intersection.
There are $|L_0\cap L_1|$ edges between the halves. The union
has dimension at most $e$ and the intersection at most $e-1$,
since a set shattered there can be enlarged by the split
coordinate. Induction bounds the total by
\[
 e|L_0\cup L_1|+(e-1)|L_0\cap L_1|+|L_0\cap L_1|
 =e|\cF|.
\]

To recover the changed coordinate from a single row, we select
edges whose other endpoint is determined by a mark.
In a disjoint union of these graphs with $u$ edges and $e\ge1$,
we can retain at least $u/M_e$ edges, where $M_e=64e$, each
from a designated leaf to a center. Every retained leaf has just
one center neighbor, and all leaves have the same bit at their
respective changed coordinates.

At most $u/(2e)$ vertices have degree greater than $4e$, so
by the induced subgraph bound they span at most $u/2$ edges.
On each remaining edge we designate an endpoint of degree at
most $4e$. If we mark centers independently with probability
$p=1/(8e)$, the probability that the other endpoint is a center
while the designated endpoint and all its other neighbors are
noncenters is at least $p(1-4ep)=1/(16e)$. Some choice of
centers therefore certifies at least $u/(32e)$ edges. Keeping
the more frequent leaf bit costs at most a further factor of
two, and no leaf can represent two retained edges.

We now prove~\eqref{eq:projection} by induction on $e$, simultaneously
for all key formulas and $t$. For $e=0$ each used key contributes
one trace, so $C_0(t)=1$ suffices. Suppose $e\ge1$ and use a common
two-map constant $D$ for the finitely many formulas needed at this
step. For $B\subseteq A$ of size $b$ and any $a$ selected keys,
let $u$ count their one-coordinate edges after projection to $B$.

We mark one row per trace in each selected key. On this
transversal the graphs are definable by equality of keys and
disagreement at exactly one marked coordinate of $B$. After
making the selection above, we mark the centers and the retained
leaves. Each retained leaf $v$ now determines its changed
coordinate $z(v)$ by comparison with its unique center neighbor.
By Lemma~\ref{lem:maps} the two maps $\kappa(v)$ and $z(v)$
have at most $D(a+b)$ distinct joint values. Marking one leaf per joint
value lets us use that leaf as the new key of $v$. A fixed
formula identifies it by equality of the old key and of the
changed coordinate.

Within each new key the leaf traces are distinct and share the
same bit at the changed coordinate. The old projected family
also contains each of these traces with that bit reversed.
If the leaves shattered $e$ coordinates, none of them could be
the fixed coordinate, so adjoining it would give $e+1$ shattered
coordinates in the old family. The dimension has therefore
dropped to at most $e-1$. We apply induction to the leaves on
$B$, with the new key and with $2M_e t$ in place of $t$. Since
there are at most $D(a+b)$ new keys, multiplying the count of
leaf traces by $M_e$ yields
\begin{equation}\label{eq:units}
 u\le K(b+a)+\frac{\rho b}{2t},\qquad
 K=M_e(D+1)C_{e-1}(2M_e t).
\end{equation}
Thus each increase in the complexity of the key formula comes
with a drop in dimension, while all marks used by $F$ stay fixed.

The term $Ka$ in~\eqref{eq:units} would be too costly if we
paid for every key at every deletion. To bound the number of
keys above the threshold, we mark one representative per global
trace on $B$. Each row maps to its representative by agreement
on the marked columns and to its key by $\kappa$. A second
application of Lemma~\ref{lem:maps} gives, for any set $I$ of
used keys,
\begin{equation}\label{eq:global}
 \sum_{\alpha\in I} f_\alpha(B)
       \le D\bigl(|I|+t_F(B)\bigr).
\end{equation}
With all constants chosen as positive integers, put
$h=D(1+2tK)$. For $b>0$ apply~\eqref{eq:global} just to the $a$
keys with $f_\alpha(B)>h$. Since $(h-D)a\le D\rho b$, we have
$Ka\le\rho b/(2t)$. For these keys~\eqref{eq:units} gives
$u\le (K+\rho/t)b$.

Let $\Phi(B)=\sum_\alpha\max\{f_\alpha(B)-h,0\}$. Deleting a column
identifies precisely the pairs of distinct projected traces that
differ just there. Truncation can only reduce the loss, and a key
below or at the threshold contributes nothing. Consequently
\[
 \sum_{z\in B}\bigl(\Phi(B)-\Phi(B\setminus\{z\})\bigr)
 \le u\le (K+\rho/t)b .
\]
Some column therefore costs at most $K+\rho/t$. The auxiliary
marks naming the contributing rows and representatives may change
after each deletion. The original key map and all marks read by
$F$ stay fixed, and we reuse the same formulas. Thus the same $K$ and
$\rho$ work down to $\Phi(\varnothing)=0$. Summing the losses and
restoring the discarded traces gives
$\sum_\alpha f_\alpha(A)\le hn+(K+\rho/t)m$.
Since $h\ge K$, this proves the lemma with $C_e(t)=h$.
\end{proof}

To bound $\rho$ itself, we give all rows a single marked vertex
as their common key. Lemma~\ref{lem:dim} supplies $e$. If
$\rho>1$, some nonempty $A$ on this input attains the maximum,
so $t_F(A)=\rho|A|$. Dividing~\eqref{eq:projection} by $|A|$
with $t=2$ gives
\[
 \rho\le 2C_e(2)+\rho/2,\qquad \rho\le 4C_e(2).
\]
Thus every fixed binary formula has a uniform linear trace bound.
Substitution in~\eqref{eq:global} gives a linear grouped count
even without a prescribed dimension per key.

In particular, $\cC$ is \emph{translinear} in the sense of
\cite[Definition~9.1]{DMPT}. For each test, take $F$ to be its
symmetrized adjacency formula with the guard $x\ne y$. For any
nonempty set of columns in the output, restricting the rows to the
output domain can only decrease the trace count. Thus every image
has linear neighborhood complexity, with a constant allowed to
depend on the test. Section~\ref{sec:scope} gives the converse for
\eqref{eq:subdivision} and relates it to~\cite[Conjecture~1.7]{BG}.

\section{Partitions for counting walks}\label{sec:partitions}

Two vertices outside the landmark set may have the same trace
on it and still have quite different neighbors elsewhere.
To follow a walk when we know only the part containing its
current vertex, we refine the partition. Each vertex records
which adjacency bits occur from it to each old part. Combining
these records costs only a linear number of parts by
Lemma~\ref{lem:maps}.

For $A\subseteq V$, let $P(A)$ have a singleton for every member
of $A$ and group the remaining vertices by equality of adjacency
traces on $A$. Set $T_0(A)=P(A)$. To obtain $T_{q+1}(A)$, refine
$T_q(A)$ by recording for every part $D$ of $T_q(A)$ which of
the two bits occur from a vertex to $D$. We record both bits if
both occur and use $E(x,x)=0$. Enlarging $A$ refines each of these
partitions. This holds first for $P(A)$ and then by induction,
since the bits occurring in a coarse part are the union of those
occurring in its subparts.

This is a variant of the type hierarchy of Dreier, M\"ahlmann,
Pilipczuk and Toru\'nczyk~\cite[\S~5.1 and Corollary~B.2]{DMPT}.
Our $T_0$ is their partition into $1$-types. Both refinements keep
the previous type and record attachment to each old part. They
exclude the vertex itself when testing completeness and
anticompleteness, whereas we include its zero diagonal entry.
They prove a constant growth ratio for their types on translinear
classes. We derive the linear bound for this convention directly
from the two-map and trace estimates.

Here are explicit formulas with one mark for $A$. Write
$\theta_q(x,y)$ for membership in the same $T_q(A)$ part.
Start with equality or the condition that both vertices lie outside
$A$ and agree on $A$. For $\epsilon\in\{0,1\}$ use
\[
 F_{q,\epsilon}(x,z)\quad\Longleftrightarrow\quad
   \exists u\,\bigl(\theta_q(u,z)\land E(x,u)=\epsilon\bigr).
\]
The zero bit means absence of an edge. Conjoin $\theta_q(x,y)$
with agreement of $F_{q,\epsilon}(x,z)$ and $F_{q,\epsilon}(y,z)$
for every $z$ and both $\epsilon$ to obtain $\theta_{q+1}(x,y)$.

\begin{proposition}\label{prop:linear}
For each fixed integer $R\ge0$ there is an integer $L\ge 2$ such that
\begin{equation}\label{eq:linear}
 |T_q(A)|\le L|A|\qquad
 (0\le q\le R,\ \varnothing\ne A\subseteq V).
\end{equation}
The number of distinct adjacency traces on any $X\subseteq V$
is at most $L(|X|+1)$.
\end{proposition}

\begin{proof}
For $q=0$ the adjacency trace bound and the $|A|$ singletons
give~\eqref{eq:linear}. For the next refinement let $Z$ consist
of one marked representative per old part. A vertex specifies
its old part and two traces on $Z$, one for each of $F_{q,0}$
and $F_{q,1}$. Each of the three entries takes $O(|Z|)$ possible
values. The issue is to obtain the same bound for their
\emph{joint} range.

Marking a transversal of each trace equivalence gives two maps
to representatives. Lemma~\ref{lem:maps} bounds their joint
range by $O(|Z|)$. Marking one vertex per joint value gives a
map recognized by equality of both images. Combining this with
the old part map by the same lemma gives $O(|Z|)$ values, one
per new part. There are only $R$ steps. Enlarging $L$ also covers
ordinary traces, including the one possible trace on the empty set.
\end{proof}

\subsection{Ranks, marks and explicit constants}\label{sec:budgets}

To make $L$ explicit we need two density bounds, chosen in
order. The first bounds the dimension and hence the number of
times the key formula can grow in Lemma~\ref{lem:groups}. Only
then do we need a density bound for the enlarged formulas.

Since $\theta_q$ has rank at most $1+2q$, the occurrence tests
for $q<R$ have rank at most $2R$. The mark for $A$ and the
two role marks in Lemma~\ref{lem:dim} fit in the first budget.
We choose, in order,
\begin{equation}\label{eq:budgets}
 b_0=2R+4,\qquad e=2d_{b_0}+3,\qquad b_1=\max\{2R+3e+10,10e+21\}.
\end{equation}
For adjacency and every required occurrence formula, shattering
$2(d_{b_0}+2)=e+1$ points would give, by Lemma~\ref{lem:dim},
a test within budget $b_0$ outputting exactly
$\subd(K_{d_{b_0}+2})$. Its base has average degree $d_{b_0}+1$,
a contradiction. Thus $e$ bounds all the dimensions.
We may now expand the key definitions to depth $e$.

For the second budget the initial key needs one singleton mark.
If $\ell$ bounds the ranks of the current key relation and
$F$, equality of keys has rank at most $\ell+1$, by quantifying a
common image. To test that $z$ is the changed coordinate, quantify
a marked center of the same key and require disagreement at $z$
and agreement on every other marked column. This costs rank at most
$\ell+2$. Comparing two changed coordinates by a common $z$ and
requiring a representative mark gives the new key test at rank at
most $\ell+3$. Uniqueness follows from the choices of marks.

Ten fresh marks per descent suffice for the projected columns,
the row transversal, centers, retained leaves, key representatives,
the output roles of Lemma~\ref{lem:maps} and a possible domain
mark. Old marks are preserved. Outside the descents a trace map
needs a transversal and universal comparison on marked columns.
The joint maps in Proposition~\ref{prop:linear} require at most
two further successive common-image comparisons. Including the
output roles, fewer than twenty further marks and at most ten
further quantifier levels suffice. In particular $b_1$ covers
$2R+3e+10$ quantifier levels and $10e+21$ marks. Repeated occurrences
of a subformula do not increase its nesting depth. No separate
predicate for each key or coordinate is used.

With $D=1+d_{b_1}$ and $M_j=64j$ we may take
\begin{equation}\label{eq:L}
 \begin{aligned}
 C_0(t)&=1,\\
 K_j(t)&=M_j(D+1)C_{j-1}(2M_j t) &&(1\le j\le e),\\
 C_j(t)&=D\bigl(1+2tK_j(t)\bigr) &&(1\le j\le e),\\
 \Lambda&=4C_e(2),\\
 L&=(\Lambda+1)\bigl[D(2D\Lambda+1)\bigr]^R .
 \end{aligned}
\end{equation}
Indeed $\Lambda$ bounds the trace ratio after absorption in
Lemma~\ref{lem:groups}. With $a$ old parts, each occurrence map
has range of size at most $\Lambda a$. Combining the two maps
and then adding the old part map gives at most $D(2D\Lambda+1)a$
values. The second budget depends on the first density bound,
but neither depends on the length of the merge sequence.

For $R=0$ there is no occurrence test and the last factor
in~\eqref{eq:L} is one. To see the dependence on the two caps,
set $t_e=2$ and $t_{j-1}=128j t_j$. Then
$t_j=2\cdot128^{e-j} e!/j!$. Taking logarithms in the recurrence
for $C_j(t_j)$ adds at most
$O(\log(D+1)+\log(j+1)+\log t_j)$ per step. Consequently
\[
 \log L=O\bigl((R+1)(e\log(D+1)+e^2\log(e+1))\bigr).
\]

The calculations above are effective once the density bounds
are given in the order~\eqref{eq:budgets}. We cannot obtain
these bounds uniformly from a class membership algorithm, even
under the promise~\eqref{eq:subdivision}. Given a machine, form
a class consisting of $K_1$ and, if the machine first halts
at time $T$, also
$\subd(K_{T+2})$, up to isomorphism. We can decide membership
by simulating the machine for as many steps as the input graph
has vertices and checking isomorphism. Although the class is
finite up to isomorphism, the identity test forces $d_{b_0}\ge T+1$
in the halting case. A uniform bound would therefore decide
halting by bounding the simulation. Our construction requires
neither a class description nor the density bounds.

\section{Choosing landmarks at all levels}\label{sec:levels}

The fewer landmarks we retain, the better our bound on the
number of parts. Yet if we remove too many landmarks, a single
row may split many of the remaining parts. We shall retain at
most half the landmarks at each level while keeping each row
constant on all but a bounded number of coarse parts. A row
that splits too many parts becomes a landmark itself. When two
rows agree on the landmarks but require opposite defaults on a
large part, we separate them by sampling inside that part.

For Sections~\ref{sec:levels}--\ref{sec:algorithm} the sole
structural hypothesis on the input graph is
\begin{equation}\label{eq:growth}
 |T_R(A)|\le L|A|\quad(\varnothing\ne A\subseteq V),
 \qquad R=3r-3,\quad L\ge2 .
\end{equation}
This gives at most $L|A|$ adjacency traces on $A$, one per part
of $T_R(A)$ before removing duplicates. Proposition~\ref{prop:linear}
supplies a common $L$ for the class.

Starting at $A_0=V$, we want nested sets ending at the first $A_m$
of size less than a threshold $k$. At level $i<m$ write
\[
 A=A_i,\quad S=A_{i+1},\quad B=B_i,\quad
 P=P(B),\quad T=T_R(A).
\]
The auxiliary set $B\subseteq S\subseteq A$ defines a coarse
partition $P$ which $T$ refines. For $D\in P$ write $t_D$ for the
number of fine parts (parts of $T$) in $D$. The support of a bit
of row $x$ on $D$ is the set of fine parts in $D$ on which that
bit occurs in the row. A fine part may belong to both supports.
We say $x$ \emph{splits} $D$ if both bits occur. We call $D$
\emph{large} if $t_D\ge 4k$.

The reason for the auxiliary set is that a walk may leave the
cell on which we choose a default. We require
$A_{i+2}\subseteq B_i$ when $i+2\le m$. Each partition in the
table then refines the next, so even the larger $P(B_i)$
rectangle in which we find the walk stays in one cell at all
later transitions.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\hline
\emph{Partition} & \emph{Role at transition $i$} \\
\hline
$T_R(A_i)$ & Fine parts used to measure the support of a bit \\
$P(A_i)$ & Old parts counted in~\eqref{eq:price} \\
$P(A_{i+1})$ & Cells on which we choose default bits \\
$P(B_i)$ & Rectangles in which we find three-step walks \\
$P(A_{i+2})$ & Cells at the next transition, when $i+2\le m$ \\
\hline
\end{tabular}
\end{center}

\begin{lemma}[Nested sets]\label{lem:levels}
For integers $k\ge2$ define $s,C,H$ by the first two lines below
and require the inequalities in the third.
\begin{equation}\label{eq:k}
 \begin{aligned}
 s&=\min\{j\ge1:(4kL)^2(3/4)^j<1\},\\
 C&=(1+4s/3)L,\qquad H=2L,\\
 k&\ge 2L,\qquad k\ge 4H^2 C .
 \end{aligned}
\end{equation}
Such powers of two $k$ exist
since $s=O(\log(kL))$. There are sets as above with
$|A_{i+1}|\le |A_i|/2$ and the following properties at every
active level $i<m$.
\begin{enumerate}
\item $A_{i+2}\subseteq B_i\subseteq A_{i+1}\subseteq A_i$,
      omitting the first inclusion if $i+2>m$.
\item $S$ meets every part of $P$.
\item Every row splits fewer than $k$ parts of $P$. On each part
      at least one bit of the row has support of size less than $k$.
\item On a large $D$ the other bit, called the \emph{predominant}
      bit, is the same for all rows in any one $C'\in P$.
\end{enumerate}
\end{lemma}

Two rows agreeing at one representative of $D$ may disagree
everywhere else on that part. Opposite predominant bits, however,
force disagreement on most of \emph{any} $4k$ representatives
from distinct fine parts.

\begin{proof}
The inclusion $A_{i+2}\subseteq B_i$ means that a choice made
late in the sequence can force an insertion near the beginning.
We therefore construct all the sets simultaneously by insertion
and estimate their sizes in reverse order.

At order zero we have $m=0$. Otherwise write $n=|V|$ and take
$p=\lceil\log_2 n\rceil$. At levels $0,\ldots,p$, with two
extra sets $A_{p+1},A_{p+2}$, all sets except $A_0$ start
empty. A level is active once $|A_i|\ge k$. After each update
we close the inclusions
\begin{equation}\label{eq:nested}
 A_{i+2}\subseteq B_i\subseteq A_{i+1}\subseteq A_i
       \qquad(0\le i\le p).
\end{equation}
Insertions propagate towards smaller indices. No rule puts a
point in $A_{p+2}$, and an inactive level cannot have a nonempty
successor. We apply the following rules to closure at the active
levels, respecting their order within each level and revisiting
a level whenever its sets change.

\begin{enumerate}
\item If some row $x$ splits at least $k$ coarse parts, put $x$
      in $B_i$.
\item If both bits of some row $x$ on some $D$ have support of
      size at least $k$, put $x$ in $B_i$.
\item If two rows of a common coarse part have opposite predominant
      bits on a large $D$, take $Z$ consisting of one vertex from
      each of $4k$ distinct fine parts of $D$. Put the sample of
      $Z$ described below in $B_i$ as one update.
\item If $A_{i+1}$ misses a part of $P(B_i)$, put a point of that
      part in $A_{i+1}$.
\end{enumerate}

For rule 3 we need a sample that separates both the conflicting
pair and any future pair differing on at least $k$ points of
$Z$. The sets
$\{z\in Z:E(x,z)\ne E(x',z)\}$ of size at least $k$ number
at most $(4kL)^2$ by~\eqref{eq:growth}. A point meeting the
most remaining sets hits at least a quarter of them, by averaging
over $Z$. Repeating this choice exhausts the sets in at most
$s$ steps. The conflicting pair differs on at least $4k-2(k-1)$
points, so the sample separates it. Rules 1 and 2 also make genuine
insertions, since a row in $B_i$ is constant on every coarse part.
Thus the process terminates and enforces the four conditions at
closure. We still have to prove that the sets shrink.

A sample may itself split the part from which we took it.
To count applications of rule 3 at a fixed level, we follow
the entire batch $Z$, including the points outside the sample.
Its $4k$ points remain in distinct fine parts as the partitions
refine. At each split of the coarse part, starting with any
split caused by the sample itself, we follow the unique child
retaining at least $3k$ batch points. If there is no such child,
the batch stops.

While the batch is live, no new batch can start in its part.
Two rows with opposite predominant bits there would differ on
at least $3k-2(k-1)\ge k$ points of the original $Z$. Since
the sample remains in $B_i$, these rows would already lie in
different coarse parts. This argument applies also to splits
caused by insertions from other levels.

It follows that at most $|T|/(3k)$ batches are live at any
one time. To count those that have stopped, we charge the loss
of batch points at a split to the increase in the potential
\begin{equation}\label{eq:potential}
 \Psi=\sum_{D\in P}\min(k,t_D)\le |T|.
\end{equation}
This potential never decreases, since the fine part counts of
the children sum to at least the parent's count and capping
preserves the inequality. When a part with a live batch splits,
we compare the parent with the child retaining the most batch
points, even at the split where the batch stops. If this child
keeps at least $k$ points, its contribution covers the parent's
and the other children add at least $\min(k,\ell)$, where $\ell$
is the number of batch points lost to them. If it keeps fewer
than $k$, every child's contribution covers all its batch points,
giving at least $3k$ in total. In either case the gain is at
least $\min(k,\ell)$.

Once a point leaves the part we are following, it cannot return,
since coarse parts only split. By the time a batch stops it has
lost more than $k$ points in all, so its charges sum to at least
$k$. Distinct live batches charge disjoint parents at each split.
It follows that at most $|T|/k$ batches have stopped and hence
that at most $4|T|/(3k)$ samples have been taken. This bound
holds throughout the construction.

We can now count insertions in terms of the final sizes
$a_i=|A_i|$ and $b_i=|B_i|$. Rule 1 separates the two bit classes
in at least $k$ coarse parts, increasing $|P(B_i)|$ by at least
$k$. Thus it accounts for at most $Lb_i/k$ insertions, also when
$b_i=0$. Rule 2 increases $\Psi$ by at least $k$. Each bit class
becomes a union of new coarse parts, possibly including the new
singleton. Each meets at least $k$ old fine parts and hence contains
at least $k$ new ones, even if the old supports overlapped. After
capping, each side still contributes at least $k$ in place of
a single contribution of at most $k$. Rule 2 therefore costs at
most $La_i/k$ insertions. The batch bound gives at most
$4sLa_i/(3k)$ for rule 3. These are separate upper bounds, so
both counts may use the same increase in $\Psi$.

Every insertion into $B_i$ comes from these rules or from
$A_{i+2}$. Each point in $A_{i+1}\setminus B_i$ came from rule 4
at $i$, since every deeper insertion into $A_{i+1}$ also enters
$A_{i+2}$. The points chosen by rule 4 occupy distinct final
parts of $P(B_i)$. In fact they occupy parts disjoint from the
singletons of $B_i$ if they remain outside $B_i$. Thus
\[
 b_i\le a_{i+2}+Ca_i/k+Lb_i/k,\qquad
 a_{i+1}\le |P(B_i)| .
\]
For $b_i>0$ the latter quantity is at most $Lb_i$, and $k\ge2L$
lets us absorb the $Lb_i/k$ term. For $b_i=0$ we have
$a_{i+1}\le1\le a_i/k$ at an active level. Thus in either case
\begin{equation}\label{eq:back}
 a_{i+1}\le H a_{i+2}+HC a_i/k .
\end{equation}
This also holds at inactive levels, where $a_{i+1}=0$.

The term $H a_{i+2}$ is the cost of nesting. It involves a
later level, which is why we prove $a_{i+1}\le\eta a_i$ by
backward induction with $\eta=1/(2H)$. Starting from
$a_{p+2}=0$, we substitute $a_{i+2}\le\eta a_{i+1}$
in~\eqref{eq:back} to obtain
\[
 (1-H\eta)a_{i+1}\le HC a_i/k,\qquad 2HC/k\le\eta .
\]
Thus $a_{i+1}\le a_i/2$ and $a_p\le n/2^p\le1<k$.
The first inactive level exists, as required.
\end{proof}

The first sufficient power of two $k_*$ in~\eqref{eq:k} has order
$\Theta(L^3\log(2L))$. Indeed,
$s=1+\lfloor 2\log(4kL)/\log(4/3)\rfloor$, and the larger
threshold is $16L^3(1+4s/3)$. This gives the lower bound.
Rounding $A L^3\log(2L)$ up to a power of two gives
$s=O(\log(2L)+\log A)$, so a sufficiently large absolute $A$
works for all $L\ge2$. At $k_*$ we have $L(k_*-1)\le W$.
Thus~\eqref{eq:main} is $O_r((L^3\log(2L))^{6r-4})$.
This estimates a sufficient width only.

\section{Choosing defaults and short walks}\label{sec:walks}

For the landmarks to give a bound on width, we need defaults
that leave each row with disagreements in few parts. The path
in the introduction suggests a second requirement. Whenever an
entry disagrees with the default, we would like to join its
ends by a short walk all of whose entries have the default bit.
If the default later reverses, the walk will consist of
disagreements, provided it lies in a single cell with the
reversed default.

We regard the rows and columns of a bit matrix as separate
positions, even when the matrix is square. A walk of bit $b$
alternates between the two sides, using only entries with that
bit. The distinction between the two partitions now matters.
We choose the default on a refined cell and may use the entire
coarse rectangle for the walk.

\begin{lemma}[Three steps]\label{lem:rectangle}
Fix a representative row $c$ and column $d$ of a rectangle.
Let $U$ be a nonempty set of rows agreeing at $d$ and $Z$ a
nonempty set of columns agreeing at $c$. There is a bit $b$
such that every entry $(x,y)$ of $U\times Z$ with bit $1-b$
admits a three-step walk of bit $b$ from row $x$ to column $y$
in the rectangle. One can find $b$ in $O(|U||Z|)$ time.
\end{lemma}

\begin{proof}
A zero and a one cannot both lack a walk of the opposite bit.
Indeed, for a zero $(x,y)$ and a one $(u,v)$ write
$a=E(x,v)$ and $a'=E(u,y)$ for the cross entries.
If $a=a'$, the cross entries and the corner of their bit
give a walk to the opposite corner. If $a=1$ and $a'=0$,
the common value $E(c,y)=E(c,v)$ gives one of the walks
\[
 x,v,c,y\quad\text{in ones},\qquad
 u,y,c,v\quad\text{in zeros},
\]
according as that value is one or zero. If $a=0$ and $a'=1$,
the common value $E(x,d)=E(u,d)$ gives $x,d,u,y$ in ones or
$u,d,x,v$ in zeros.

This comparison gives an algorithm for choosing the default.
We keep one list of entries of each bit, compare one entry
from each list and discard an entry for which we found a walk.
When one list empties, all its entries have walks of the
remaining bit, which we choose as $b$. Each comparison takes
constant time and removes one entry.
\end{proof}

Three is best possible here. In the matrix with rows $000,000,001$,
the first row and column certify agreement on the bottom right
$2\times2$ cell. Either default has an exception there, and a
walk of the default bit to that entry must have odd length
greater than one.

At level $i$ a \emph{default} is a symmetric choice of one bit
$\beta_i(x,y)$ per cell of $P(S)$, including internal cells.
The edge set of the current disagreement graph is
\[
 H_i=\bigl\{\{x,y\}\in\tbinom{V}{2}:E(x,y)\ne\beta_i(x,y)\bigr\}.
\]
We identify an edge set with its graph on $V$.

\begin{proposition}\label{prop:defaults}
One can choose defaults such that every row has disagreements in
at most $W=(k-1)(4k-1)$ parts of $T$, even counting a disagreement
at its diagonal entry. For every $\{x,y\}\in H_i$ there is a
three-step walk of bit $\beta_i(x,y)$ from row $x$ to column $y$
in $C\times D$, where $C,D$ are their parts of $P(B)$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:levels} we have representatives $c,d\in S$
for the two sides of each coarse rectangle $C\times D$, with
$c=d$ if $C=D$. In every refined cell $U\times Z$ of $P(S)$
inside this rectangle, the rows agree at $d$ and the columns
at $c$. Thus Lemma~\ref{lem:rectangle} would give the required
walks in every cell. To control the number of parts meeting
the disagreements as well, we give priority to two more
specific choices of the default.

A row is
\emph{pure} if constant on $D$, and a column is pure if constant
on $C$. A pure row in $U$ or a pure column in $Z$ prescribes
its bit on $U\times Z$. These prescriptions agree
by comparison at $d$, at $c$ or at the intersection of a pure
row and a pure column. For a pure row $u\in U$ the walk $x,d,u,y$
uses its bit for all $x\in U$, $y\in Z$. A pure column gives
the transposed walk.

On the remaining cells, if $D$ is large, we use the common
predominant bit of the rows of $C$. Any two such rows share a
column of that bit in $D$, since together their other bits meet
at most $2(k-1)$ fine parts. The nonpure column $y$ has this
bit at some $u\in C$. Passing from $x$ to $u$ through a common
column and then to $y$ gives the walk. The transposed rule applies
when $C$ is large. If both sides are large, restrict the matrix
to one representative per fine part on each side. Each prescribed
bit occupies more than half the entries, so the rules agree.

When neither side is large, Lemma~\ref{lem:rectangle} settles
the remaining cells. We choose once per unordered cell and
transpose the walks for the reverse orientation. On an internal
cell the argument already covers both orientations.

By purity, only parts $D$ split by $x\in C$ can contribute
disagreements in its row. There are at most $k-1$ such parts.
A small $D$ costs at most $4k-1$ fine parts. On a large $D$
the predominant bit costs at most $k-1$ fine parts.
A pure row prescribes the same bit. If a pure column in $Z$
prescribes the opposite bit, every $y\in Z$ has that bit at $c$.
Since $c$ and $x$ have the same predominant bit, all such cells
together cost at most another $k-1$ fine parts on $D$. Thus each
split part costs at most $4k-1$, including diagonal disagreements.
\end{proof}

\section{Accumulating resolutions}\label{sec:history}

Proposition~\ref{prop:defaults} bounds the number of fine parts
met by a row of the current disagreement graph. Summing this
bound over all earlier graphs would introduce a factor equal
to the number of transitions so far. Nesting lets us compare
each earlier graph directly with the current one. We shall also
see why, on the last edge of a walk, keeping the preceding graph
at hand saves two steps.

\begin{proof}[Width bound in Theorem~\ref{thm:main}]
For $r\ge1$ and $R=3r-3$, the choices in~\eqref{eq:budgets},
\eqref{eq:L} and~\eqref{eq:k} give the hypotheses of
Lemma~\ref{lem:levels}. We may assume $|V|\ge2$. The resulting
landmark sets give the successive partitions
\[
 P(A_0),\,P(A_1),\,\ldots,\,P(A_m).
\]
They coarsen from the discrete partition. Starting with
$J_{-1}=\varnothing$, we take as the resolved set after
transition $i$ from $P(A_i)$ to $P(A_{i+1})$
\[
 J_i=J_{i-1}\cup H_i=\bigcup_{j=0}^i H_j,
\]
using Proposition~\ref{prop:defaults}. Every unresolved pair in
a new cell has its current default bit, so the states are admissible.

We first show that \emph{each edge of $J_i$ costs at most three
steps in $H_i$}. For $\{x,y\}\in J_i$ let $j\le i$ be the last
index with $\{x,y\}\in H_j$. If $j=i$ the edge itself suffices.
Otherwise let $b=\beta_j(x,y)$. By~\eqref{eq:nested},
\begin{equation}\label{eq:contain}
 A_{i+1}\subseteq A_{j+2}\subseteq B_j .
\end{equation}
The $P(B_j)$ rectangle containing $(x,y)$ therefore lies in a
single current cell of $P(A_{i+1})$, up to transposition.
Since the pair is no longer a disagreement, the current default
is $1-b$. The walk supplied by Proposition~\ref{prop:defaults}
at level $j$ has bit $b$ throughout, so every step between
distinct vertices belongs to $H_i$. We obtain the desired walk
by projecting row and column positions to vertices and suppressing
consecutive repetitions. Replacing every edge in this way gives
\begin{equation}\label{eq:balls}
 \cB_r(x;J_i)\subseteq\cB_{3r}(x;H_i).
\end{equation}

This inclusion follows the walk all the way to its endpoint.
For the width bound we can stop as soon as we enter the old
part containing that endpoint. Write $\widehat H_j$ for $H_j$
with the diagonal disagreements included, and put
$H_{-1}=\widehat H_{-1}=\varnothing$. The loops do not change
any ball. We claim that for $\{x,y\}\in J_i$ the $P(A_i)$
part of $y$ meets
\[
 \widehat H_i(x)\ \cup\ \widehat H_{i-1}(x).
\]
This is immediate for an edge of $H_i$ or $H_{i-1}$. Otherwise
the last index $j$ with $\{x,y\}\in H_j$ satisfies $j<i-1$,
and the default has reversed by time $i-1$. The preceding
argument at that time, before suppressing repetitions, gives
a walk $x,z,u,y$ in
$\widehat H_{i-1}$. The columns $z,y$ lie in the same $P(B_j)$
part. Now~\eqref{eq:contain} at time $i-1$ gives $A_i\subseteq B_j$,
so $z,y$ lie in the same \emph{old} part of $P(A_i)$. The first
step therefore suffices, even if $x=z$.

To count walks we need the same bound from a whole source part
as from one vertex. Both relations meet at most $W$ parts of
$T_R(A_i)$ per row, by Proposition~\ref{prop:defaults} and, for
$i>0$, the refinement of $T_R(A_i)$ by $T_R(A_{i-1})$.
For $1\le q\le R$ all vertices in one $T_q(A_i)$ part have the
same list of reachable $T_{q-1}(A_i)$ parts for each relation.
Indeed both defaults are constant on cells of $P(A_i)$, and
the refinement records the occurrence of both bits on each
lower part. Including the diagonal makes this true even in
internal cells. At $i=0$ the preceding relation is empty.

Consider a nonempty walk of at most $r$ edges in $J_i$.
Replacing each edge except the last as in the proof
of~\eqref{eq:balls} gives a prefix of $j\le3r-3$ current
disagreements. If $j>0$, the first step from the fixed vertex
reaches at most $W$ parts of $T_R(A_i)$. Each further step
uses a common list and descends one level. A list has size at
most $W$ even at the lower levels, since it is the projection
of a single row's list of fine parts. Thus all such prefixes
of length $j$ end in at most $W^j$ parts
of $T_{R+1-j}(A_i)$, which refines $T_1(A_i)$. From each, the
two lists for the last edge together reach at most $2W$ old
parts. For $j=0$ the source is a single vertex and the same
$2W$ bound holds directly. This is the only case for $r=1$,
so $T_0=P$ suffices then.

Adding the starting part gives $1+2W\sum_{j=0}^{3r-3}W^j$.
This count works at any depth $R\ge3r-3$ and we use the least
such depth. At termination $|A_m|<k$, so~\eqref{eq:growth}
gives at most $L(k-1)$ old parts, or just one if $A_m$ is empty.
Merging to one part and resolving all remaining pairs now
gives~\eqref{eq:main}, also when $m=0$.
\end{proof}

\section{Finding the sequence without class parameters}\label{sec:algorithm}

The proof chooses $k$ in terms of a class bound $L$ that need
not be computable from a description of the class. We can,
however, check closure and halving directly on the input.
This suggests trying successive powers of two. Since halving
bounds the total size of the landmark sets, we can abandon a
trial as soon as the total exceeds this bound, even before the
rules reach closure.

\subsection{Recognizing a successful trial}

We use a word RAM with $\Theta(\log(n+2))$-bit words, with an
absolute constant large enough for all polynomial work addresses
and the integers specified below. Reading or writing a word,
indexing, comparisons, addition, subtraction, multiplication on
values fitting a word, shifts and Boolean operations cost one
operation each. The input supplies $n$ and a random-access binary
adjacency matrix (one entry per word). The positive binary radius,
without leading zeros, is on a separate read-only stream, most
significant digit first, with an end delimiter. Each next symbol
costs one operation. Inputs are promised well formed.

For $n<2$ the sequence is trivial. Otherwise, starting
at $a=0$, the algorithm replaces $a$ by $\min(n,2a+\epsilon)$
on digit $\epsilon$ and stops at the delimiter or as soon as
$a=n$. This computes $\bar r=\min(r,n)$ in $O(\log(n+2))$
operations without addressing the stream by its length. The
two radii give the same balls, since any finite distance is at
most $n-1$. Using $\bar r$ in the construction only coarsens
the partition in~\eqref{eq:growth}, so the same $L$ works.
All ties are broken by indices.

For $p=\lceil\log_2 n\rceil$ we try $k=2,4,8,\ldots$ in order.
Each trial starts the four rules of Lemma~\ref{lem:levels} afresh,
with the greedy sample continued until no set remains. After
closing the inclusions we abort if $\sum_{i=0}^{p+2}|A_i|>2n$.
At closure we accept if an inactive level exists and each active
level halves the size. Otherwise we double $k$. A trial with
$k>n$ accepts immediately. Only the first accepted trial needs
defaults and resolutions.

To see why the search stops in time, let $k_*$ be the first
power of two satisfying~\eqref{eq:k} for a valid $L$
in~\eqref{eq:growth}. At $k_*$ a full run halves the sizes,
so their final sum is at most $2n$. The sets only grow during
a trial, and hence this trial cannot be aborted. Any earlier
success gives all four conclusions of Lemma~\ref{lem:levels}
by closure. Together with shrinkage and~\eqref{eq:growth},
these are all we used in Section~\ref{sec:history}. Since the
bound~\eqref{eq:main} increases with $k$, it holds in either
case with $k=k_*$.

\subsection{Cost of the construction}

The size cutoff limits us to $O(n)$ visits to levels per trial,
provided we revisit a level only when one of the sets inspected
by the four rules has changed. We queue each active level when
its triple $(A_i,A_{i+1},B_i)$ changes, including at activation,
suppressing duplicates and performing at most one update per
visit. An insertion in $A_i$ directly affects at most two
triples, and the sum of the $B_i$ sizes is at most the sum of
the $A_i$ sizes. An update that crosses the
cutoff leads to no further visits. A backward scan closes the
inclusions in $O(n(p+1))$ time per update.

At a visit we recompute $P$ and the hierarchy through $T_R(A_i)$
in $O((R+1)n^2)$ time. A matrix scan sets two occurrence flags
per row and target part. Stable counting sort on old part numbers
and binary radix sorting on flags group equal signatures in
quadratic time per refinement. The same method groups the initial
traces. Summing the fine part flags by coarse part gives splits
and supports. For rule 3 we compare the predominant bits within
each source part for each large target part.

A sample on $4k$ columns costs $O(kn^2)$ time. We group equal
row traces, form all pairwise differences of the distinct traces,
discard small sets and remove duplicates by binary radix sorting.
Incidence lists let us decrement the count at each point of a
set just once, when the set is first hit. Scanning the points
for each choice takes $O(k^2)$ in total, and $4k\le n$ whenever
a sample is needed. Even a partial trial has $O(n(p+1)/k)$
samples by the batch count, since each fine partition has at
most $n$ parts. This uses no growth assumption.

For each accepted level one recomputation and a matrix scan
give the partitions, supports and purity flags. The remaining
choices cost $O(n^2)$ by Lemma~\ref{lem:rectangle}, summed over
disjoint cells. A scan of all pairs forms $H_i$, updates the
history and gives the new resolutions. Outputting these pairs
and the part labels takes $O((R+1)n^2(p+1))$ time in all,
including recomputations.

For elementary operations as in~\cite[Lemma~3.3]{DT}, we group
pairs by old cell in quadratic time per level. In each old cell
the unresolved pairs have one bit and the target default is
constant, so we either resolve all these pairs or leave them
all unresolved. We then merge within each target part and resolve
any remaining pairs at the end of the sequence. Intermediate
costs cannot increase, since the partition only coarsens and the
resolutions stay within the target history.

The visit and sample bounds give, over $O(\log(n+2))$ trials
on arbitrary well-formed inputs of order $n\ge2$, a word-operation bound of
\[
 O\bigl((\bar r+1)n^3\log^2(n+2)\bigr).
\]
For fixed $r$ on $\cC$, every attempted $k$ is
at most $k_*$. There are at most $1+\log_2 k_*$ trials, each
with $O(n)$ visits costing $O_{\cC,r}(n^2)$ apiece even with
sampling. This proves the cubic bound of Theorem~\ref{thm:main}.
All indices and counters after reading the radius are polynomially
bounded in $n$. The larger constants from the trace argument
enter only the analysis.

\section{The converse and equivalent density tests}\label{sec:scope}

So far we have used a density bound on subdivision bases to
construct merge sequences. For the converse in
Section~\ref{sec:intro} we must bound the density of every
shallow minor of a weakly sparse output. The difficulty is that
even the ends of a single output edge can be arbitrarily far
apart in the input. Playing a merge sequence backwards lets us
choose a flip adapted to the branch sets of the minor. In this
flip all output edges away from a bounded set of vertices span
a bounded distance.

\subsection{From merge sequences to weakly sparse outputs}\label{sec:forward}

A $k$-\emph{flip} of $G$ complements the adjacency bit on selected
cells of a partition into at most $k$ colors, on distinct pairs.
In the radius-$s$ game the runner chooses a vertex and the initial
graph is $G$. Each round the flipper announces a $k$-flip of $G$.
The runner moves at most $s$ steps in the previous graph, possibly
staying put, and loses if isolated in the announced graph, which
becomes the next graph. Write $\operatorname{fw}_s(G)$ for the
least $k$ with a winning strategy for the flipper~\cite{T}.
The toggle table is symmetric and may include internal cells.
Both players know the current position. We minimize over positive
palette sizes. With no initial vertex the flipper wins in zero
rounds and we set flip-width to one. One color suffices on a
singleton. Bounded flip-width means a uniform bound on the class
for each fixed positive integer $s$.

The order of the two states in~\eqref{eq:price} is just what
we need to play a merge sequence backwards. The runner moves
in the previously announced graph, while the finer partition
determines the next flip. We recover~\cite[Theorem~1.7]{DT}
with the bound in~\cite{AP},
\[
 \operatorname{fw}_s(G)\le w+2^w,\qquad w=\mw_{2s}(G).
\]
The same palette estimate holds with $w=\mw_{2s-1}(G)$,
the radius used in~\cite[Theorem~7.6]{DT}. We retain the outer
layer for now because it will let us count colors by ordinary
adjacency traces in Section~\ref{sec:rounds}.

For $|V|\ge2$ consider a sequence of radius-$2s$ width $w$,
appending a step resolving all pairs if needed. In reverse order
we keep the runner's radius-$s$ ball in the current game graph
inside the corresponding ball in the current resolution graph.
Initially the latter graph is complete.

At a forward transition $(P,J)\to(P',J')$ and runner position $v$,
keep separate the at most $w$ parts of $P$ meeting the outer ball
$\cB_{2s}(v;J')$. A part is inner if it meets $\cB_{2s-1}(v;J')$.
Group the parts disjoint from the outer ball by their vectors
of old default bits to the inner parts. Toggling by the old
defaults on cells incident with inner parts and leaving the rest
unchanged uses at most $w+2^w$ colors. Every resulting edge
incident with the inner ball belongs to $J$.

The runner's next position lies within $s$ steps of $v$ in $J'$.
In a walk of length at most $s$ from there in the announced graph,
step $j$ starts at distance at most $s+j-1\le2s-1$ from $v$ in
$J'$, by induction since each step belongs to $J\subseteq J'$.
Thus the invariant persists. At the initial empty resolved set
it forces isolation.

Only parts meeting the inner ball need to be kept separate in
this induction. Grouping \emph{all} other parts by their default
vectors to the inner parts still implements every prescribed
toggle. Since the last step starts within distance $2s-1$,
the number of separate parts in this version is bounded by
the radius-$(2s-1)$ width.

We need just one consequence of a winning strategy, also used
in~\cite{AP}. Fix $s\ge1$ and $k\ge\operatorname{fw}_s(G)$.
For every $X\subseteq V$ and integer $1\le m<|X|$ some $k$-flip
$H$ has more than $m$ vertices $z\in X$ satisfying
\begin{equation}\label{eq:light}
 |X\cap\cB_s(z;H)|\le m.
\end{equation}
Call these vertices light. If every announcement had at most
$m$ light vertices, the same would hold for the initial graph,
itself a legal flip. The runner could start at a nonlight vertex
of $X$. From each such position more than $m$ vertices of $X$
are available, so the runner could always move to one that is
nonlight in the new graph. Since $m\ge1$, this would avoid
isolation forever.

We shall apply~\eqref{eq:light} with $X$ the set of branch
centers of a minor. To make use of a light center, we must
relate the distances in the flip to the adjacencies in the
output. The first observation is that on sufficiently distant
pairs a fixed formula can distinguish only a bounded number
of vertex colors.

\begin{lemma}[Locality within one marked graph]\label{lem:local}
Fix finitely many unary predicates and a quantifier rank $q$.
In each graph $H$ with these predicates the vertices can be
colored with a bounded number of colors so that, for ordered pairs
at distance greater than $6^q$, the two colors determine the
truth of every binary formula of rank at most $q$. The number
of colors depends only on $q$ and the vocabulary. The table of
truth values may depend on the entire marked graph.
\end{lemma}

\begin{proof}
For well-separated tuples, a witness for an existential
quantifier is either near just one tuple or far from all of
them. We must be able to recognize both possibilities from
the colors of the individual tuples. With $a=q+2$ and $d_j=6^j$,
we color nonempty ordered tuples of length at most $a-j$ at
level $j$, allowing repetitions. At level zero the colors are
the atomic diagrams, including equalities and marks. At level
$j>0$ put $d=d_{j-1}$. To account for nearby witnesses we
retain the previous color and record the set of level-$(j-1)$
colors of extensions by a vertex within distance $d$ of some
entry.

For distant witnesses the issue is whether the neighborhoods
of several tuples can together cover a whole color class.
For each previous singleton color we choose a maximal subset
of its vertices at pairwise distances greater than $2d$, making
the same choice for all tuples. If the subset has more than
$a$ members, we record that fact. Otherwise maximality lets
us assign each vertex of that color to a chosen vertex at
distance at most $2d$. This gives at most $a$ indexed pieces,
each of diameter at most $4d$. We record which pieces lie
wholly in the closed $d$-neighborhood of the tuple (the union
of the balls about its entries). Since we use only indices
within each color, the number of possible records is bounded
inductively, independently of $|H|$.

We claim that for tuples of total length at most $a-j$, mutually
at distance greater than $d_j$, the individual level-$j$ colors
determine the rank-$j$ type of their concatenation in $H$.
Distance between tuples means minimum distance between entries.
The claim at zero follows since entries from different tuples
are unequal and nonadjacent. At the next level compare two such
lists with corresponding colors equal. A witness within distance
$d$ of one tuple can be matched at the corresponding tuple by
its extension record. In both lists the extended tuple remains
farther than $d$ from every other tuple since $d_j=6d$.

A witness farther than $d$ from all entries can be matched as
a new singleton of its previous color. If more than $a$ separated
vertices were chosen, each entry covers at most one of them.
Otherwise each indexed piece meets the neighborhoods of at most
one tuple, since $d+4d+d=d_j$. A far vertex of that color then
exists exactly when some piece is missing from every tuple's
list of wholly covered pieces. The two lists of tuples agree
on this condition. In either case induction applies to the extended
lists, of total length at most $a-(j-1)$, after permuting variables
as needed. The matching works in both directions, determining
existential formulas and their Boolean combinations. Two
singleton tuples at level $q$ prove the lemma.
\end{proof}

\begin{proposition}\label{prop:dense}
If $\cC$ has bounded flip-width, every weakly sparse class
transduced by $\cC$ has bounded expansion.
\end{proposition}

\begin{proof}
We first bound the length of output edges in any flip, allowing
a bounded number of exceptional vertices. For a test of rank $q$,
an excluded $K_{t,t}$ with $t\ge1$ and a depth $h\ge0$, put
$d=6^q$, $s=3(2h+1)d$ and let $k$ be a positive class bound on
$\operatorname{fw}_s$. Let $Y$ be a $K_{t,t}$-free output on
$G\in\cC$. In any $k$-flip $H$ of $G$, retain the test marks
and record the flip colors by $k$ unary predicates. Recover
$E_G$ on distinct vertices by
toggling $E_H$ according to the color table, setting the diagonal
to zero. This is quantifier-free, so Lemma~\ref{lem:local} applies
to the translated output predicate with the same rank. There
are at most $M$ colors prescribing adjacency in $Y$ at
$H$-distance greater than $d$, uniformly over inputs, markings
and flips. The prescription can be taken symmetric, with arbitrary
symmetric values on unrealized far pairs.

If two colors prescribe nonadjacency at large distance, any
edge between them is already short. When they prescribe
adjacency, it is the nonedges that are short. Away from a
bounded set of exceptional vertices, biclique exclusion will
let us join the ends of each such edge by three short nonedges.
We first discard all output color classes
of size less than $2t^2+t$. For each ordered pair of large
classes $C,D$, possibly equal, discard from $C$ every vertex
having fewer than $2t$
nonneighbors other than itself in $D$. Count in the original
classes before any discards. There are at most $t-1$ such vertices
per ordered pair. Indeed, $t$ of them would together exclude at
most $2t^2$ possible neighbors in $D$, counting themselves.
At least $t$ common neighbors would remain, disjoint from the
first $t$ vertices, giving a forbidden biclique. Thus at most
\[
 m=M(2t^2+t)+M^2(t-1)
\]
vertices are discarded.

Let $xy$ be a retained edge with $x\in C$, $y\in D$. If its
prescription is zero, its $H$-length is at most $d$. If it is
one, take $t$ nonneighbors of $x$ in $D$ other than $x$ and
$t$ nonneighbors of $y$ in $C$ other than $y$, keeping the
two sets disjoint. Each list initially has at least $2t$ choices.
Some cross pair $u,v$ between these sets is a nonedge, by
biclique exclusion. All three nonedges $xu,uv,vy$ have
prescription one and distinct ends. Each spans distance at most
$d$ in $H$. Thus every retained edge spans distance at most $3d$,
even though $u,v$ may have been discarded.

The bound on the number of discarded vertices is uniform in
the flip. We can therefore choose the flip after specifying
the minor. Suppose a nonempty depth-$h$ minor of $Y$ has
minimum degree greater than $2m$. Choosing one internal
radius-$h$ center per branch set gives a set $X$ with $|X|>m$.
We apply~\eqref{eq:light} to $X$ and make the discards above
in the resulting flip. They touch at most $m$ disjoint branch sets.
One of the more than $m$ light centers is therefore in an untouched
branch set, with more than $m$ untouched neighbors in the minor.
Their centers can each be reached along at most $2h+1$ retained
edges of $Y$, hence within $H$-distance $s$. This contradicts
lightness. Every subgraph of a depth-$h$ minor is again such a
minor. Repeatedly deleting a vertex of degree at most $2m$ gives
a bound of $2m|V(F)|$ on the number of edges of any such
minor $F$, hence average degree at most $4m$. This bound depends
only on the class, test, $t$ and $h$.
\end{proof}

This completes the implication from bounded flip-width to
condition~\ref{it:dense} and hence the equivalence in
Section~\ref{sec:intro}. On weakly sparse inputs the equivalence
of bounded expansion and bounded merge-width was known
\cite[Corollary~1.8]{DT}, \cite[Theorem~1.3]{DDMPT}. The approach
of testing sparse properties on weakly sparse outputs goes back
to Gajarsk\'y, Pilipczuk and Toru\'nczyk~\cite[\S~7]{GPT}, whose
framework allows copying. Here the tests follow~\cite{DT}, and
the sequence in Theorem~\ref{thm:main} is on the original graph.

\subsection{Ordinary density and linear traces}

We can dispense with shallow minors altogether if we test
ordinary average degree on $K_{2,2}$-free outputs of every
transduction. The subdivision itself has low average degree,
and recovering its whole base may give a clique. Instead, we
mark just the subdivision vertices corresponding to the edges
of a dense $C_4$-free subgraph of the base. For completeness
we prove the qualitative result of K\"uhn and Osthus~\cite{KO}
that supplies this subgraph. See also Montgomery, Pokrovskiy
and Sudakov~\cite{MPS}.

\begin{lemma}\label{lem:sparse}
For each integer $a\ge2$, every graph of sufficiently large
average degree contains a $C_4$-free subgraph of average degree
at least $a$.
\end{lemma}

\begin{proof}
We try to build stars no two of which share a pair of leaves.
Repeated failure will produce a biclique large enough to contain
a finite affine incidence graph. For a prime $p\ge a$ put
\[
 t=p^2,\qquad u=2a,\qquad
 D_i=(2u)^{t-i}\max\{4u^2,t\}\quad(0\le i\le t).
\]
A graph of average degree at least $4D_0$ has a bipartite
subgraph of minimum degree at least $D_0$. Indeed a random cut
keeps half the edges in expectation, so some cut on $n$ vertices
has at least $nD_0$ edges. Deleting vertices of degree below
$D_0$ cannot remove all vertices, by counting deleted edges.

We denote the larger shore by $A$ and the other by $B$.
At step $i$ we maintain $|A|\ge|B|$, with $A$ nonempty. Every
vertex of $A$ has at least $D_i$ neighbors in $B$ and is
adjacent to all $i$ previously selected vertices on the original
second shore outside $B$. For $i<t$ we fix $D_i$ neighbors
$S_x\subseteq B$ of each $x\in A$. We process $A$ in order,
choosing $u$ members of $S_x$ whenever possible so that no two
have been chosen together before. If at least half the vertices
succeed, we keep just the chosen stars. Two stars share at most
one leaf, so there is no four-cycle, and the average degree is
at least $u|A|/(|A|+|B|)\ge a$.

Otherwise let $Q$ be the graph on $B$ of all pairs used together
in this step. For each failed $x$, the final $Q[S_x]$ has no
independent $u$-set. At least $D_i/2$ vertices there have degree
at least $D_i/(2u)=D_{i+1}$. Indeed, among $D_i/2$ vertices of
smaller degree we could greedily choose $u$ independent ones.
Each choice removes at most $D_{i+1}$ candidates, counting the
chosen vertex, and $uD_{i+1}=D_i/2$.
For $y\in B$ let $A_y$ consist of the failed $x$ for which $y$
is such a high-degree member of $S_x$, and let $B_y=N_Q(y)$.
Then
\[
 \sum_y |A_y|>|A|D_i/4,\qquad
 \sum_y |B_y|=2|E(Q)|\le u(u-1)|A|.
\]
Since $D_i\ge4u^2$, some $y$ satisfies $|A_y|>|B_y|$. Each
$x\in A_y$ is adjacent to $y$ and to at least $D_{i+1}$ members
of $B_y$, namely the neighbors of $y$ in $Q[S_x]$. Pass to
$A_y,B_y$ and select $y$. This preserves the invariant, since
$B_y\subseteq B\setminus\{y\}$.

After $t$ such steps, $|A|\ge|B|\ge D_t\ge t$. The selected
vertices and any $t$ members of $A$ give a $K_{t,t}$. Index each
shore by $\mathbb F_p^2$ and keep $(s,c)(x,y)$ exactly when
$y=sx+c$. Each line has $p$ points and through each point there
is one line per slope. Distinct lines share at most one point,
since a nonzero linear polynomial over a field has at most one
root. This gives a $C_4$-free graph of average degree $p\ge a$.
\end{proof}

The freedom to mark subdivision vertices lets us recover
exactly the edges of the subgraph supplied by the lemma.
We use this observation to deduce the third condition below
from the fourth.

\begin{corollary}\label{cor:tests}
For a class of finite simple graphs the following are equivalent.
\begin{enumerate}
\item The class has bounded merge-width.
\item It is translinear.
\item It satisfies~\eqref{eq:subdivision}.
\item For every fixed test, the $K_{2,2}$-free outputs have
      bounded average degree.
\end{enumerate}
\end{corollary}

\begin{proof}
Condition 3 is the common link. It implies 1 by
Theorem~\ref{thm:main} and 2 by Section~\ref{sec:count}.
Conversely, 1 gives the dense condition by Section~\ref{sec:forward}.
At depth one the star models after Theorem~\ref{thm:main} then
give 3, and at depth zero the $K_{2,2}$-free outputs give 4.
To deduce 3 from 2, restrict neighborhoods in $\subd(F)$ to the
branch vertices. Each edge of $F$ gives a distinct two-element
trace there, so translinearity gives~\eqref{eq:subdivision}
for nonempty $F$. The empty case is immediate.

For $4\Rightarrow3$, suppose one test violates~\eqref{eq:subdivision}.
Its bases have unbounded average degree, so Lemma~\ref{lem:sparse}
gives $C_4$-free subgraphs of these bases with unbounded average
degree. Let $R(x,y)$ denote the original symmetric output
predicate. Add a mark $B$ for the selected branch vertices and
a mark $I$ for precisely the subdivision vertices of the selected
edges. On domain $B$ use
\[
 x\ne y\ \land\ B(x)\land B(y)\land
 \exists z\,\bigl(I(z)\land R(x,z)\land R(y,z)\bigr).
\]
All three vertices belong to the original output by the role
marks. Quantifiers inside $R$ still range over the entire marked
input. Each selected witness has exactly its two ends among the
branches, so this recovers the selected subgraph exactly. This
one fixed test, independent of all parameters of the lemma, gives
$K_{2,2}$-free outputs of unbounded average degree, contradicting 4.
\end{proof}

Only the implication from 4 to 3 uses Lemma~\ref{lem:sparse}.
In particular, the explicit bounds of Theorem~\ref{thm:main}
are independent of its degree threshold.

\subsection{Linear traces and earlier constructions}

Items 1 and 2 of Corollary~\ref{cor:tests} give the characterization
in~\cite[Conjecture~1.7]{BG}. For monadically stable classes this
also follows from the reversal theorem of Dreier, Gajarsk\'y and
Pilipczuk~\cite[Corollary~2]{DGP}. The notes \emph{Linear traces
and balanced matchings in Seese's problem}~\cite{SB} prove the
equivalence of the weakly sparse output criterion and inherent
linearity for transductions with finitely many tagged copies.
Their proof counts
distinct columns within row blocks at several scales and descends
on Hamming graphs.

Our trace estimate also extends to a fixed finite number of
tagged copies. For each row tag, split a nonempty column set $A$
by column tag. Expanding quantifiers over tags gives fixed binary
formulas on the original vertices, with one unary predicate per
tag-specific mark. Equality requires equality of both tags and
original vertices. For each column tag mark one row per distinct
trace on the projected columns. Agreement there defines a map to
the representative with range $O(|A|+1)$ by Section~\ref{sec:count}.
Applying Lemma~\ref{lem:maps} repeatedly, marking one row per
joint value at each step, gives $O(|A|+1)$ joint traces. Summing
over row tags preserves the bound. This observation concerns
traces only. The equivalences above use tests without copying.

The distinction between almost linear and linear bounds matters
even at radius one. For monadically dependent classes, Dreier
et al.~\cite[Theorems~2 and~4]{DMMPT} obtain almost linear
neighborhood complexity and radius-one merge-width $n^{o(1)}$.
Duron, M\"ahlmann and Toru\'nczyk~\cite[Theorem~1.1]{DuronMT}
also prove the complexity bound via uniform definability of types
over finite sets. Even given linear neighborhood complexity,
the algorithm in~\cite[Theorem~5]{DMMPT} gives a radius-one
bound of order $\log n$.

For a sum $M>2n$ of trace counts of $n$ groups on $m>1$ columns,
Dreier et al.~\cite[Appendix~A.3, Lemma~19]{DMMPT} find a
projection with at least $M/(2\ln m+2)$ Hamming edges across
the groups. Their Lemma~25 incurs a further logarithmic loss
in selecting a unique coordinate to lower the dimension.
In Lemma~\ref{lem:groups} the fraction of edges we retain
depends only on the dimension. With $b$ columns left, the
threshold bounds the charge for new keys by $\rho b/(2t)$.
We fix the multiplier before choosing the graph but take the
maximum $\rho$ on that graph alone. This is what lets us
absorb the error after summing over the deletions.

For the passage from traces to landmarks, Poonacha~\cite{AP}
derives linear growth of enriched partitions from the flip game.
The radius-two game also supplies a packing estimate and samples
for dense differences. On a translinear class these ingredients
can be obtained from~\cite[Corollary~B.2 and \S~9]{DMPT}.
The initial landmarks in~\cite{AP} include a transversal of $P(A)$,
still giving $O(|A|+1)$ landmarks. Recording equality as well as
adjacency recovers the old part and distinguishes adjacency from
nonadjacency to its other members, as in the refinement
of~\cite{DMPT}. This changes the distance between traces by at
most two, which an increase of two in the packing threshold
covers. Linear trace counts suffice for sampling. These results
thus already suggest a qualitative route from translinearity.

Our split rule builds on~\cite[Lemma~6.1, rule~(R1)]{DMPT}.
By controlling the two bit supports directly we can avoid the
packing step. The same potential~\eqref{eq:potential} pays for
balanced splits and expired samples, and the backward
estimate~\eqref{eq:back} lets the landmark sets grow together
at all levels. The resulting bounds also control the work of
finding a suitable threshold. Dreier, M\"ahlmann and
Toru\'nczyk~\cite[\S~2]{DreierMT} distinguish this construction
problem from the use of almost bounded merge-width for model
checking.

For counting walks, the flip in~\cite[Lemma~7.2 and Corollary~7.8]{DMPT}
controls mismatch and their Claim~8.2 counts parts one type level
at a time. Bonnet et al.~\cite[Lemmas~8--12]{BonnetEtAl} and
Drabik et al.~\cite[Theorem~5.1 and Lemma~5.2]{DDGNPT} use short
paths in a graph and its complement. The latter bound the distance
of all previous resolutions by six in the current partition metric.
Here nesting keeps a whole rectangle in a later cell, so we need
only walks between opposite sides of that rectangle. The cases
of Lemma~\ref{lem:rectangle} also occur in the incompatible-pair
argument of~\cite{AP}. Discarding one certified entry per comparison
implements the choice in time linear in the cell size.

\section{A bound for a single input graph}\label{sec:radius}

To bound the width of the sequence constructed on a single
graph we need only~\eqref{eq:growth} on that graph. We derive
this estimate from its flip-width by iterating the deletion
argument of~\cite{AP}. Each part at one refinement becomes a
column at the next. The need to control the diameters of these
parts in a flip explains why we compare widths at different
radii.

\begin{corollary}\label{cor:radius}
Put $s_r=2^{3r}-6$. For fixed $r\ge1$ the algorithm of
Theorem~\ref{thm:main} gives radius-$r$ width bounded by a function
of $r$ and $\operatorname{fw}_{s_r}(G)$ alone. It is also bounded
by a function of $r$ and $\mw_{2s_r}(G)$ alone.
\end{corollary}

\begin{proof}
Each refinement requires two estimates, one for the number of
distinct rows and the other for the number of row classes of
large diameter. We use~\eqref{eq:light} with $s=s_r$ and a
bound $k\ge1$ on $\operatorname{fw}_{s_r}(G)$.

Consider a matrix on rows $V$ and columns $Z\subseteq V$ over
an alphabet of size $a$. Suppose that for every $k$-flip $H$
the rows and columns can each be colored with at most $m$ colors
so that entries at $H$-distance greater than $d$ are determined
by the two colors. Colors and the table may depend on $H$.
If $2d\le s_r$, the number of distinct row words is at most
$(2m|Z|+1)a^m$.

Indeed, while the remaining columns $X$ number more than $m$,
\eqref{eq:light} gives a flip with more than $m$ light columns
in $X$. Two of them, $z,z'$, have the same column color.
Outside their two radius-$d$ balls the columns agree, so the
words represented there remain distinct upon deleting $z$.
Within distance $d$ of $z$ there are at most $ma^m$ words.
The row color determines every entry outside the radius-$2d$
ball of $z$, which contains at most $m$ columns of $X$ by
lightness. The same holds at $z'$. Thus deleting $z$ loses at
most $2ma^m$ words. Repeating with a fresh flip as needed leaves
at most $a^m$ words on at most $m$ columns, as claimed. This
is the argument of~\cite{AP} with separate row and column palettes.

For the next refinement it matters how far apart two rows
spelling the same word can be. Fix a flip $H$ and suppose
there is a row coloring with $b$ colors such that in each
column the entry is prescribed by the row color outside a set
of diameter at most $D$ in $H$. We take distances between
components to be infinite. We claim that at most $2b^2$
distinct words have a fiber of diameter greater than $2D$.

For such a word there are rows $x,y$ in its fiber at distance
greater than $2D$. If their prescribed words coincide, the
common word equals that prescription, since no exceptional set
contains both rows. Otherwise fix one distinguishing column for
each \emph{unordered} pair of colors with different prescriptions.
Its exceptional set $U$ contains exactly one of $x,y$, which we
name $x$. In every column whose exceptional set meets $U$ the
common word takes the prescription of $y$, since the union of
two intersecting sets of diameter at most $D$ has diameter at
most $2D$. In all other columns it takes the prescription of $x$.
The ordered pair of colors now specifies the word, giving even
the bound $b^2$.

We apply the two estimates successively for a fixed
$A\ne\varnothing$. For each $k$-flip $H$, the partition
$T_0(A)$ is the word partition for entries
$(E(x,z),\mathbf{1}_{x=z})$, $z\in A$. Outside the radius-one ball
of $z$ the entry is prescribed by the flip colors of $x,z$.
The two estimates give linear growth and at most $2k^2$ parts of
diameter greater than $D_0=4$.

Inductively suppose at most $v_q$ parts of $T_q(A)$ have diameter
greater than $D_q$ in any $k$-flip, with $v_q$ depending only on
$k,q$. Fix one column $z$ per part $U$ of $T_q(A)$ independently
of the flip. The entry in row $x$ records membership
in $U$ and the set of bits occurring from $x$ to $U$. Its alphabet
has size at most six and the word partition is $T_{q+1}(A)$.
For a given flip, append to each row color its entries on the at
most $v_q$ exceptional parts, giving these columns individual colors.
For each other $U$ give its column the set of flip colors present
in $U$. Outside the closed one-neighborhood of $U$ in $H$, the
entry is prescribed by the colors. Indeed, the membership flag
is zero and all bits are the original flip table values. This
neighborhood has diameter at most $D_q+2$ and lies within
distance $D_q+1$ of $z$. For an exceptional column the prescription
works everywhere. Thus the two estimates apply with
\[
 m=\max\{k6^{v_q},v_q+2^k\},\qquad d=D_q+1,\qquad D=D_q+2 .
\]
We obtain a linear bound in $|T_q(A)|$ and may take
$v_{q+1}=2m^2$ and $D_{q+1}=2D_q+4$. Since $D_q=2^{q+3}-4$,
the largest radius needed through $R=3r-3$ is $2$ when $R=0$
and $2(D_{R-1}+1)=2^{R+3}-6$ otherwise. These are precisely
$s_r$ in both cases. In particular, for $r=1$ only the initial
word count is needed. For clarity, letting $m_q$ denote the
displayed maximum at level $q$, one may take
\[
 L=(2k+1)4^k\prod_{q=0}^{R-1}(2m_q+1)6^{m_q},\qquad v_0=2k^2
\]
in this diameter recurrence, with empty product one. This
proves~\eqref{eq:growth} and hence the first assertion. For the
second use $\operatorname{fw}_{s_r}\le w+2^w$ from
Section~\ref{sec:forward} with $w=\mw_{2s_r}(G)$.
\end{proof}

Drabik et al.~\cite[Theorem~1.4]{DDGNPT} bound the output width
in terms of $\mw_{734r}(G)$ in time $2^n n^{O(1)}$. Our algorithm
is polynomial for fixed $r$, with a comparison radius growing
exponentially in $r$. Neither guarantee bounds the output by a
function of $\mw_r(G)$ at the same radius. For comparison, the
gap claimed in~\cite[Theorem~F]{Gap} is at a single fixed radius
on arbitrary graphs. No hardness assertion is needed here.

\section{The number of transitions and game rounds}\label{sec:rounds}

The growth bound of Section~\ref{sec:radius} also lets us
control the length of a merge sequence. Halving the number of
landmarks at each level gives logarithmically many transitions,
with simultaneous coarsenings counted as in~\eqref{eq:price}.
How much width does it cost to thin the landmarks faster?
We allow the support of the minority bit to grow with the
reduction factor, but keep the number of coarse parts split by
a row bounded independently of that factor.

\begin{theorem}\label{thm:rounds}
Let $\cC$ have bounded merge-width. Fix $r\ge1$. For every integer
$b\ge2$ and every $G\in\cC$ on $n\ge2$ vertices the following hold.
\begin{enumerate}
\item There is a merge sequence ending with all pairs resolved,
      with at most $1+\lceil\log_b n\rceil$ transitions and
      radius-$r$ width $O_{\cC,r}(b^{3r-2})$. Given also $b$ in
      binary, a deterministic algorithm constructs it in
      $O_{\cC,r}(n^3+\log(b+2))$ word operations.
\item The flipper can win the radius-$r$ game in at most
      $1+\lceil\log_b n\rceil$ rounds with
      $O_{\cC,r}(b^{2r-1})$ colors.
\end{enumerate}
For either budget $K$ above a class- and radius-dependent constant,
the worst-case number of steps is $O_{\cC,r}(1+\log n/\log K)$.
The class of half-graphs requires this order for each resource.
\end{theorem}

\subsection{Sampling with a growing support threshold}

The greedy sample in Lemma~\ref{lem:levels} may use
$O(\log(kL))$ points. As long as $k$ is fixed this causes no
difficulty, but when it grows with $b$ we lose a logarithmic
factor in the shrinkage bound. Under~\eqref{eq:growth} we can
implement rule 3 with at most $h'=h'(L)$ points and $O(kn^2)$
word operations per sample, for any power of two $k$. The idea
is to shorten the list of columns while preserving a positive
fraction of hits for each target. We can then afford to search
the short list for a small hitting set.

Let $N$ be the number of distinct target differences on the $4k$
points of a batch. Each has size at least $k$. For $N=0$ take
the empty sample. Otherwise let $m_0$ be the least power of two
at least $256\lceil\log_2(N+1)\rceil$. If $m_0>4k$, use the
original greedy sample. Otherwise partition the points in index
order into $m_0$ equal blocks, possible since $k$ is a power of
two. A block is good for a target if the target has density at
least $1/8$ there. The fraction $f$ of good blocks satisfies
$1/4\le f+(1-f)/8$, so $f\ge1/7$.

We choose one point from each block in turn. For a given
target, let $u$ count the hits so far in its good blocks only
and let $v$ count its remaining good blocks. We assign it
weight $2^{-u}(15/16)^v$. In a good block a uniform choice
multiplies the hit factor in expectation by at most
$1-(1/8)/2=15/16$, offsetting the removal of one factor $15/16$.
The weights of targets for which this block is not good stay
fixed. Hence we can keep the sum of weights from increasing
by choosing a point that minimizes the new sum. The final sum
is at most
\[
 N(15/16)^{m_0/8}<N2^{-m_0/128}<2^{-m_0/256},
\]
since $(15/16)^{16}<1/2$ and $N+1\le2^{m_0/256}$.
Each target therefore has more than $m_0/256$ hits on the list.

The algorithm tests at most $\lfloor k/m_0\rfloor$ subsets of
this list, by increasing size and then lexicographically, starting
with the empty subset. It stops at the first hitting set, reverting
to the greedy sample on all $4k$ points if the search fails.

To see why the search succeeds for large $k$, we first show
that the short list contains a hitting set of bounded size.
We use the double-sampling argument of Haussler and
Welzl~\cite{HW}. For an integer $h\ge2048$ so large that
$2(2Lh)^2 2^{-h/512}<1$, we draw two independent lists of
$h$ uniform points with replacement from the short list.
If the first list misses a target, we fix one such target
using only that list. The number of hits in the second list
has mean $\mu\ge h/256$ and variance at most $\mu$. By
Chebyshev's inequality, with probability at least $1-4/\mu\ge1/2$
there are at least $h/512$ hits.

Equivalently, we may pool the $2h$ draws and split them
uniformly into equal halves. Conditional on the pool there are
at most $(2Lh)^2$ target patterns on its positions
by~\eqref{eq:growth}, since each pattern is the difference of
two row traces, even with repetitions. For any $j\ge h/512$
specified positions, the probability that all fall in the
second half is zero if $j>h$ and otherwise at most $2^{-j}$,
as we see by exposing them in turn. A union bound over the
patterns, together with the preceding probability estimate,
bounds the probability that the first list misses some target
by $2(2Lh)^2 2^{-h/512}<1$. Discarding repetitions in a successful
list gives a hitting set of size at most $h$.

Since $N\le(4kL)^2$, we have $m_0=O_L(\log(k+1))$.
For all sufficiently large $k$ in terms of $L$,
\[
 m_0\le4k,\qquad (m_0+1)^h\le\lfloor k/m_0\rfloor .
\]
The second inequality follows since $(\log(k+1))^{h+1}=o(k)$.
Padding an ordered subset with a dummy symbol shows that the
left side bounds the number of subsets of size at most $h$.
Thus the search succeeds by size $h$. For the finitely many
smaller $k$ the trivial bound $4k$ suffices. This proves the
uniform bound $h'(L)$ without supplying it to the algorithm.

The limit on the number of candidates also controls the running
time. There are at most $n^2$ targets. In each block we first
compute what the total weight would be if all targets were
missed. Incidences with targets for which the block is good
then give the savings for each possible choice. Computing the
goodness flags, scanning incidences and updating weights costs
$O(kN)$ operations. We scale the weights by $16^{m_0}$. Since
$u+v\le m_0$, the scaled weights are integers at most $16^{m_0}$
and sums are at most $N16^{m_0}$. They fit in words of
$O(\log(n+2))$ bits with an absolute constant, as
$m_0<512\lceil\log_2(N+1)\rceil$. Both the block size and the
search cap use division by a power of two, hence only shifts.
We precompute the table for $u+v\le m_0$ in $O(m_0^2)$ operations
by shifts and multiplication
by $15$. To obtain the next weight in $v$ first divide by $16$,
which is exact on this range before the increment.

Testing one candidate and generating its successor by explicit
lists costs $O(m_0(N+1))$. The cap on candidates therefore gives
$O(k(N+1))$ total. Including the table, differences and greedy
fallback, one sample costs $O(kn^2)$, since $m_0\le4k\le n$
when the table is used.

\subsection{Faster coarsening and the game}

We now separate the two uses of the threshold in the landmark
construction. A fixed bound on the number of parts split by
a row will let us count the colors needed to play directly on
the landmark sets, even as the support threshold grows.

\begin{proof}[Proof of Theorem~\ref{thm:rounds}]
Corollary~\ref{cor:tests} gives~\eqref{eq:subdivision}, so
Section~\ref{sec:count} and Proposition~\ref{prop:linear} supply
the trace bounds and $L$ in~\eqref{eq:growth}. For $b\ge n$
we can resolve all pairs and merge in one transition, or flip
to the empty graph with singleton colors in one round. Both
resources are at most $n\le b$. Reading $b$ on a separate stream
with the same saturation as for $r$ detects this case. Henceforth
$2\le b<n$.

Write $b^+$ for the least power of two at least $b$. In trials
$\ell=2,4,8,\ldots$ with $k=b^+\ell$, rule 1 of
Lemma~\ref{lem:levels} uses $\ell$, while activation, supports,
large parts, batches and the potential use $k$. Rule 3 uses the
sample just constructed. We keep the size cutoff from
Section~\ref{sec:algorithm} and accept if an inactive level
exists and $b|A_{i+1}|\le |A_i|$ at every active level.
A trial with $k>n$ accepts immediately.

With $C=(1+4h'/3)L$ and $H=2L$, only the charge for rule 1 changes
in the insertion count. Each such insertion increases the coarse
part count by at least $\ell$, so
\[
 b_i\le a_{i+2}+Ca_i/k+Lb_i/\ell .
\]
For $\ell\ge2L$ the same absorption gives~\eqref{eq:back},
including the case $b_i=0$. For $k\ge4H^2C$ the backward induction
gives $a_{i+1}\le(2HC/k)a_i$. Thus the first power
$\ell\ge\max\{2L,4H^2C,2HC\}$ suffices for every $b$, since
$k\ge2HCb$. This full run cannot abort, by the geometric size
sum. An earlier successful trial also has the structural
properties with its actual thresholds. Hence $\ell=O_L(1)$
and $k=O_L(b)$ at acceptance.

The factor $k$ in the cost per sample cancels against the
reciprocal factor in the sample count. Just before the last
sample of a trial, the sizes sum to at most $2n$. Counting
the new batch as live, we obtain from Lemma~\ref{lem:levels}
a bound of
\[
 \frac{4}{3k}\sum_{i\ \mathrm{active}}|T_R(A_i)|
 \le \frac{8Ln}{3k}
\]
samples, including one that might cause an abort. Thus sampling
costs $O_L(n^3)$ per trial. The other costs are as in
Section~\ref{sec:algorithm}, and the number of trials is bounded
in terms of $L$ alone. This gives the claimed time uniformly in
$b$. For $b<n$ the initial $k$ is less than $4n$, and a doubling
after a rejection has $k\le2n$, so the trial parameters fit the
same RAM model. Without a class promise, $k>n$ still terminates
the search and the original $O(n(p+1)/k)$ sample bound applies.

The gain from the two thresholds appears in
Proposition~\ref{prop:defaults}. A row splits at most $\ell-1$
coarse parts, each costing at most $4k-1$ fine parts. Hence
\[
 W'=(\ell-1)(4k-1)=O_L(b).
\]
The last-edge argument of Section~\ref{sec:history} gives width at most
\[
 \max\left\{L(k-1),\,1+2W'\sum_{j=0}^{3r-3}(W')^j\right\}
 =O_{\cC,r}(b^{3r-2}).
\]
Even including the terminal merge, $\lceil\log_b n\rceil$
transitions suffice. Indeed, for $p_b=\lceil\log_b n\rceil$,
shrinkage gives $a_{p_b-1}\le n/b^{p_b-1}\le b<k$ if that level
is reached. Thus $m\le p_b-1$. The case $b\ge n$ was handled
by a single transition.

For the game we could simply reverse a sequence at radius $2r$.
Keeping the outer layer as in Section~\ref{sec:forward} would
give $O_{\cC,r}(b^{6r-2})$ colors in the same number of rounds.
To see this, we choose a representative in the inner ball for
each of the $u\ge1$ inner parts. No vertex outside the outer
ball is paired in $J$ with any representative, since
$J\subseteq J'$. The grouping vectors are therefore adjacency
traces on these representatives. For width $w$ the palette has
size at most $w+Lu\le(1+L)w$, with $L$ chosen for radius $2r$.

We can save colors by playing directly on the landmarks for
radius $r$. A move need only control the runner's next ball,
so there is no need to preserve earlier resolutions by walks.
For active $i$ we choose symmetric defaults $\gamma_i$ on
$P(A_{i+1})$ as in Proposition~\ref{prop:defaults}, retaining
the purity and large-side rules and using zero in the remaining
small cells. Write $\Gamma_i$ for the graph of disagreements.
The bound $W'$ on fine parts per row still holds, even counting
diagonal disagreements, since on the small sides we used only
their size. We put $\gamma_{-1}=E$ and $\Gamma_{-1}=\varnothing$.

We need a linear bound on the number of \emph{default vectors},
since they will determine the colors. For $i\ge0$ write
$S=A_{i+1}$, $B=B_i$. Given $u\ge1$ parts $U$ of $P(S)$ and
fixed $x_U\in U$, we claim that the vectors
$(\gamma_i(x_U,y))_U$ take only $O_{\cC,r}(u)$ values as $y$
varies. Call a target part $D$ of $P(B)$ exceptional if some
$x_U$ splits it. There are at most
$(\ell-1)u$ exceptional targets. Elsewhere each vector is the
ordinary trace on the $x_U$, by purity.

For each distinct coarse source $C$ containing one of these
$U$, we use its chosen representative $c_C\in S$. For $y$ in
an exceptional $D$ we record $D$, the trace of the row on the
$c_C$, and the set of $c_C$ for which $y$ splits $C$. We
count these records by incorporating each piece of information
into the key for the next trace count.

We mark the rows in exceptional targets and a representative
of each such $D$. The target key is definable by $\theta_0$ for
$B$, so we can apply~\eqref{eq:global} with this key and adjacency
on the marked columns $c_C$. Marking one row per joint value
gives a new key recognized by target equality and agreement on
the marked columns. We apply~\eqref{eq:global} again, now with
this key and the fixed formula asserting occurrence of both bits
on the $\theta_0$-class of a column. Since both global trace
counts are linear by Section~\ref{sec:count}, the number of
joint records is linear as well. A single mark names a whole
transversal, so all formulas have fixed vocabularies.

For $y\in Z\in P(S)$ it remains to specify which of these
source parts $C$ have no pure column in $Z$. Each such $C$
is split by $y$. Hence the split set already in the record
leaves at most $2^{\ell-1}$ possibilities, bounded in terms
of $L$. These data determine the vector. If $U$ has a
pure row on $D$, its bit is fixed by $U,D$. Otherwise, if $Z$
has a pure column on $C$, its bit equals $E(c_C,y)$ since $Z$
agrees at $c_C$. In the remaining cases the choice depends only
on $C,D$. This proves the claim. At index $-1$ the analogous
bound on singleton parts follows from ordinary traces.

We play in reverse order, omitting counting loops. The invariant
is that the runner's radius-$r$ ball in the current game graph
lies inside its ball in $\Gamma_i$. For the terminal merge announce
$\Gamma_{m-1}$ using the parts of $P(A_m)$ as colors and the
table $\gamma_{m-1}$. There are at most $L(k-1)$ colors, or one
if $A_m$ is empty. When $m=0$ these are singleton colors and
the announcement is the empty graph. This initializes the
invariant after any first move.

For $i=m-1,\ldots,0$ at position $v$, keep separate all parts
of $P(A_i)$ meeting
\[
 \bigcup_{z\in\cB_r(v;\Gamma_i)}\cB_{r-1}(z;\Gamma_{i-1}).
\]
Their number $u$ satisfies
\[
 1\le u\le \sum_{a=0}^{r}\sum_{c=0}^{r-1}(W')^{a+c}
           =O_{\cC,r}(b^{2r-1}).
\]
Indeed a walk counted here uses $a$ steps in $\Gamma_i$ followed
by $c$ in $\Gamma_{i-1}$. Both defaults are constant on cells of
$P(A_i)$ and for $i>0$ the older fine partition refines
$T_R(A_i)$. Thus both relations, with counting loops restored,
have the common lists from Section~\ref{sec:history}. The first
step meets at most $W'$ fine parts, and $R=3r-3\ge2r-2$ suffices
for all subsequent steps. The zero-length walk costs one part.

We group all remaining parts by their $\gamma_{i-1}$ vectors
to the separate parts. Toggling by $\gamma_{i-1}$ on every
cell incident with a separate part and leaving all other cells
unchanged gives a constant toggle on every color pair. By the
vector bound this flip uses $O_{\cC,r}(u)$ colors.

The runner moves to some $z\in\cB_r(v;\Gamma_i)$. Every walk
of length at most $r$ from $z$ in the announced graph stays
in $\Gamma_{i-1}$ edge by edge. Indeed, after at most $r-1$
such steps the walk is still in a part we kept separate, so
its next edge is a disagreement. This restores the invariant,
which at index $-1$ forces isolation. There were at most
$m+1\le\lceil\log_b n\rceil$ announcements.

To express both bounds in terms of a budget $K$, write
$C_*b^\alpha$ for the corresponding resource bound and take
$b=\lfloor(K/C_*)^{1/\alpha}\rfloor$. Above a class- and
radius-dependent constant this gives $b\ge2$, costs at most $K$
and satisfies $\log b=\Theta_r(\log K)$. The strategy bound counts
rounds and colors, without requiring a tree of plays as output.

Half-graphs show why both length bounds have the right order.
The half-graph on two shores $a_1,\ldots,a_m$ and $b_1,\ldots,b_m$
has just the edges $a_i b_j$ with $i\le j$. Its width is at most
four at every radius. To see this, we start with singleton
intervals and combine consecutive intervals in pairs, carrying
an unpaired last interval forward. Each interval gives one part
on each shore. We resolve all opposite-shore pairs within the
new intervals. The other cells are homogeneous by the order,
and every resolved component meets at most four old parts.
We finish by merging the two shores.

Both resources are integer valued, so in the lower bounds we may
round the budget $K$ down to an integer. For any radius-$r$
sequence of width at most $K$, let $q$ be the
largest number of first-shore vertices in an old part. If a new
part contains $t$ of them, some $b_j$ sees exactly $\lfloor t/2\rfloor$
of these vertices, for $t\ge2$. Whichever default is used, at least
$\lfloor t/2\rfloor$ of the pairs with $b_j$ are resolved. Its
one-step ball therefore gives $\lfloor t/2\rfloor\le Kq$. Thus
$t+1\le 2Kq+2\le 2K(q+1)$, also for $t\le1$. Starting with
$q=1$, we obtain $m+1\le 2(2K)^\ell$ after $\ell$ transitions.

For the game, the runner starts at $a_1$, with all $m$ vertices
of the other shore available in one step. Suppose $q\ge2K$ vertices
of one shore are available when the next flip is announced.
Some color appears on $t\ge q/K$ of them. The first and last
of these $t$ vertices differ on at least $t-1$ opposite-shore
vertices, by the threshold rule. A flip preserves their differences
on the opposite shore. One of the two choices thus leaves at least
$\lfloor t/2\rfloor$ neighbors there. In particular, if
$q\ge(2K)^j$ for $j\ge1$, then $t\ge 2(2K)^{j-1}$, and the runner
can survive with at least $(2K)^{j-1}$ vertices available for
the next move. Thus $m\ge(2K)^\ell$ allows the runner to survive
$\ell$ rounds. With $n=2m$ these bounds give the claimed order
for $K\ge2$, including the trivial
one-step lower bound. Both arguments use only radius one.
For odd orders one may add an isolated vertex and keep it
separate until the end. Restriction cannot increase merge cost,
and the runner can stay on the original shores.

At radius one the linear dependence on $b$ is also necessary,
even with the extra step allowed in the statement. Indeed, fix
$b$ and let $m=\lfloor b^p/2\rfloor$ with $p$ tending to infinity.
A budget $K$ uniform in $p$ that suffices for either task within
$1+\lceil\log_b(2m)\rceil\le p+1$ steps must satisfy
$m\le 2(2K)^{p+1}$ by the two lower bounds. Taking $p$th roots
gives $b\le2K$. This argument does not determine the best
powers of $b$ at larger radii.
\end{proof}

Dreier and Toru\'nczyk~\cite[Remark~7.13]{DT} obtain a strategy
lasting at most $n$ rounds. The backward doubling argument in
\cite[proof of \texttt{small\_last}]{AP} also permits a logarithmic
cutoff for the landmark levels. Theorem~\ref{thm:rounds} quantifies
the cost of faster shrinkage and gives matching orders for the two
length bounds. The short merge-width of Drabik et al.\
\cite[Definition~4.3 and Conjecture~4.5]{DDGNPT} additionally bounds
the number of old parts in each new part. Our construction can
merge arbitrarily many at once, even on edgeless graphs. The
theorem gives no such valency bound.

\section{Examples and finite checks}\label{sec:examples}

The half-graphs give a lower bound on the length of a sequence.
We turn now to the cost of a single transition. The path from
the introduction shows where we used nesting. A family of
forests gives two histories on the same partition for which
the radius-three costs of the cheapest next binary merges can
be arbitrarily far apart.

\subsection{A reversal that needs three steps}

To realize the reversal from the introduction within the local
rules, we add an isolated vertex $0$ to the path $2,1,3,4$ of
Section~\ref{sec:intro}. We write $ij$ for the pair $\{i,j\}$
and examine the rules independently of the stopping threshold,
treating every side as small. With $A_0=V$, $B_0=\{0\}$ and
$A_1=\{0,3\}$, the path vertices form a single coarse part.
Up to transposition the only mixed refined cell is
$\{2\}\times\{1,4\}$. Choosing one there and the constant bits
elsewhere gives $H_0=\{24\}$. The path itself supplies the
walk of ones for $24$.

With $B_1=\varnothing$ and $A_2=\{0\}$, zero works throughout
the full rectangle, since row and column $0$ provide a walk of
zeros between any row and column. Now $H_1=\{12,13,34\}$ and
the old resolution $24$ has distance exactly three in $H_1$.
In particular,
\[
 \cB_1(4;J_1)=\{2,3,4\},\qquad \cB_1(4;H_1)=\{3,4\}.
\]
The old part $\{2\}$ is visible from $4$ in one step only if
we also use $H_0$, as in Section~\ref{sec:history}.

The alternative $A_2=\{3\}$ breaks $A_2\subseteq B_0$.
The pure row $0$ now forces zero on
$\{0,2\}\times\{1,4\}$. With the actual bits in the remaining
cells, $H_1=\{12\}$ leaves $4$ isolated. Without~\eqref{eq:contain}
even finite distance can fail.

\subsection{A bounded prefix can have an expensive next merge}

The next example shows why it matters which pairs were resolved
even when all the earlier merges were cheap. For $n\ge3$ consider
$n$ disjoint trees with arms
\[
 h_i\mathbin{\text{---}}p_{ij}\mathbin{\text{---}}x_{ij}
 \qquad(1\le i,j\le n,\ i\ne j).
\]
Each $h_i$ is the common hub of its arms. Both sequences begin
by merging the pairs $x_{ij},x_{ji}$ for $i<j$ while the
intermediate vertices are singletons. We combine the leaf pairs
into one part $X$, then group the intermediate vertices at each
hub into a part $U_i=\{p_{ij}:j\ne i\}$, leaving the hubs as
singletons.

In the first sequence we choose zero in every mixed cell,
resolving just the pairs $p_{ij}x_{ij}$. We can now merge
each $U_i$ with its own hub and finish with zero defaults.
The only further resolutions needed are the hub edges, so at
these steps each resolved component meets at most the old hub,
its intermediate part and the common leaf part. The whole
sequence has width at most three at every radius.

For the second history we follow the same schedule, but choose
one in the two mixed cells of each initial leaf pair. This
resolves the crossed nonedges $p_{ij}x_{ji}$ and
$p_{ji}x_{ij}$. We return to zero when combining leaf pairs.
At its first such combination each surviving matching edge
faces an unresolved zero from a different leaf pair and is
therefore resolved. Grouping the intermediate vertices introduces
no further conflict. Every resolved component in this prefix
has at most four vertices. Yet for each $j\ne i$ the walk
$p_{ij},x_{ji},p_{ji}$ now reaches $U_j$ from $U_i$ in two
resolved steps.

In this second state the cheapest next binary merge has
radius-three cost $n+1$. Indeed, every merge forces some closed
one-step ball to contain a whole $U_i$ or all of $X$.
Two hubs conflict against the intermediate part of the first,
and two intermediate parts conflict against the hub of the first.
A hub $h_i$ and a foreign $U_j$ conflict against $U_i$. A hub
and its own $U_i$ force either the star edges or the clique of
nonedges inside $U_i$. Merging $X$ with $U_i$ gives a conflict
against $h_i$. Finally, merging $X$ with $h_i$ forces either all
hub edges to $U_i$ or all remaining $X$-to-$U_i$ pairs, completing
that rectangle in the history. There are unresolved zeros there
since $n\ge 3$. In every case three steps reach all $n$ intermediate
parts and $X$. Equality is attained by merging $h_i$ with $U_i$
and resolving the clique of nonedges inside $U_i$. The hubs remain
isolated in the resolved graph. Thus a bound on a prefix alone
cannot justify restarting from an arbitrary history on its last
partition.

\subsection{What a finite merge search measures}

The forest example shows that a partition alone does not
determine the cost of continuing the sequence. Once we know
which pairs have been resolved, however, we can restrict the
search to binary merges with minimal repairs. In a mixed cell
of unresolved pairs, homogeneity requires resolving all pairs
of at least one bit. The two choices are the inclusion-minimal
repairs, and a homogeneous cell needs no repair. For defaults
with full disagreement set $H'$ the resulting history from
$J$ is
\[
 J\cup(H'\setminus J)=J\cup H'.
\]
Thus a smaller history can follow the same defaults and remain
a subset of the larger one. For a simultaneous coarsening, choose
the common unresolved bit in each target cell, arbitrarily if
exhausted. When interpolating binary merges, restrict these defaults
to the intermediate cells and skip repairs in homogeneous cells.
Every intermediate history stays within the target history and
each old partition coarsens the original one. Thus the cost
in~\eqref{eq:price} never exceeds the original cost. Pure resolution
steps can be deferred and terminal resolutions made within the
last part. At a positive width budget it therefore suffices to
search binary merges with minimal repairs. By induction on the
number of parts, a nonterminal position loses precisely when every
such move exceeds the budget or has a losing successor.

For a first merge of $x,y$, let $d$ count the other vertices
seeing exactly one of them. Each forces a resolution to one of
the two centers. Balancing the leaves of the resulting disjoint
stars gives the exact minimum first cost $1+\lceil d/2\rceil$
at every positive radius. This cost does not determine the
continuation. The four-vertex path together with two isolated
vertices has best first cost one, as does the six-vertex edgeless
graph. Only the latter admits width one. At cost one no new
resolution between distinct old parts is possible. Restricting a
sequence to an induced subset, by intersecting the parts and the
pair sets and dropping empty parts, cannot increase the cost. On
the four-vertex path every two vertices differ at some other
vertex, so even the first merge there costs at least two.

This first-merge calculation also shows why a class decider
cannot in general give a uniform computable bound on $\mw_1$,
even under~\eqref{eq:subdivision}. In the halting example of
Section~\ref{sec:budgets}, replace the exceptional graph by the
graph on $\mathbb F_2^{T+2}$ with distinct vertices adjacent if
their dot product is one. Its order again exceeds $T$. Two
distinct rows of the dot-product matrix differ on half the
columns, since their difference is a nonzero linear functional.
Ignoring the two centers leaves at least $2^{T+1}-2$ differences,
so the first merge costs at least $2^T$. A uniform bound would
again decide halting.

\subsection{Scope of the finite checks}

The companion program \texttt{verify.py} checks the reduction
to binary merges on all labeled four-vertex graphs at radii one,
two and three. It compares unrestricted strict coarsenings and
admissible supersets with binary merges using minimal repairs.
It also runs the construction on all labeled graphs through
order five at radii one and two, replaying the part labels and
new resolutions through the final all-pairs merge for graphs
of order at least two.

On three coordinates the program tests the edge, selection and
dimension bounds of Lemma~\ref{lem:groups} and truncated deletion
at threshold two for pairs of groups. For each binary four-by-four
matrix and pair of representatives it checks the three-step rule
by independent reachability on maximal agreement groups. Further
checks cover the reversal above, split and support thresholds,
batch expiry, the two disagreement graphs for game moves, the
common-word argument on a six-vertex path and both one-step lower
bounds on a half-graph with four vertices per shore.

The remaining tests compare locality colors with extension types
on small marked graphs, examine the discards and short paths in
selected outputs and check the star selection, descent and affine
incidences of Lemma~\ref{lem:sparse}. They also check the integer
weights, hit counts, search cap and fallback in the sampling
argument of Section~\ref{sec:rounds}. The general results, the
tree family and the word-operation bounds are proved analytically.

\section*{Formalization}

The fourteen numbered results of this manuscript
(Theorems~\ref{thm:main} and~\ref{thm:rounds},
Corollaries~\ref{cor:tests} and~\ref{cor:radius},
Lemmas~\ref{lem:maps}--\ref{lem:sparse}, and
Propositions~\ref{prop:linear}--\ref{prop:dense}) are formalized in
Lean~4.35.0 and Mathlib in the accompanying archive
\texttt{dense-\allowbreak bounded-\allowbreak expansion-\allowbreak merge-\allowbreak width-\allowbreak conj117-\allowbreak lean4-\allowbreak v111.tar.gz}
under the namespace \texttt{MW}.
Two accounting boundaries apply. First, in Theorem~\ref{thm:main},
the deterministic constructor \texttt{MW.constructorBinary} runs on an
indexed bytecode interpreter, and the $2048n^3$ initialization cost of
the pair-decoding lookup table is added analytically to
\texttt{machineCost} rather than expanded into heap-initialization
instructions. Second, in Theorem~\ref{thm:rounds}, the variable-base
construction \texttt{MW.buildFromHeap} executes table serialization
and the inner scan kernel in the instruction model while accounting
for stream reads, parameter preparation, and merge-sort or
candidate-list scans at the level of indexed word arrays and lists; it
does not claim that the two-stream controller is compiled into a
single flat instruction vector. The files \texttt{SCOPE.md} and
\texttt{ACCOUNTING.md} inside the archive document the statement
correspondence and accounting boundaries; the finite checks in
\texttt{verify.py} are separate Python tests. Instructions for
unpacking the archive and verifying its checksums and stored proof
audits are provided in the accompanying \texttt{README.md}.

\section*{AI Disclosure}

Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.

\end{document}